\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=26mm,bottom=27mm,headheight=22pt,headsep=10pt,footskip=28pt]{geometry}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage[bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\definecolor{ink}{RGB}{18,71,79}
\definecolor{slate}{RGB}{69,84,98}
\definecolor{rulegray}{RGB}{164,180,183}
\definecolor{pale}{RGB}{189,203,206}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Unimodality and peak positions of the q-Narayana numbers of type m},
  pdfsubject={Conjecture 1 of Rodelet--Causse and Tevlin},
  pdfkeywords={q-Narayana numbers, unimodality, Gaussian binomial coefficients, Lean 4}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .38pt\hfill}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.0ex \@plus -1ex \@minus -.3ex}{1.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -.8ex \@minus -.3ex}{.85ex \@plus .2ex}%
  {\normalfont\large\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}

\newcommand{\qb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!q}}
\newcommand{\half}{\tfrac12}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\tab}[1]{Table~\ref{#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\repo}[2]{\href{https://github.com/2752792453s-star/q-narayana-unimodality/#1}{#2}}
\DeclareMathOperator{\sinc}{sinc}

\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\setlist{leftmargin=1.8em,itemsep=2pt,parsep=0pt,topsep=4pt}
\allowdisplaybreaks[1]
\newcommand{\leanfile}[2]{\repo{blob/2c9d488d79294778a35dd4677800beb94ce04ad9/Narayana/#1.lean\#L#2}{\code{#1.lean}}}
\title{Unimodality and peak positions of the $q$-Narayana numbers of type $m$}
\date{December 2026}
\author{}
\makeatletter
\renewcommand{\maketitle}{%
 \begin{center}
   \begin{minipage}{.78\linewidth}
     \centering\LARGE\bfseries\@title\par
   \end{minipage}\par\vspace{8pt}
   {\small\color{slate}\@date\par}
 \end{center}}
\makeatother
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Unimodality and peak positions of the q-Narayana numbers of type m}{title}
\maketitle
\begin{abstract}
We prove Conjecture~1 of Rodelet--Causse and Tevlin on the unimodality
of the coefficients of the $q$-$m$-Narayana numbers. Write $a=k_0$ and
$b=n-m-k_0$, where $k_0$ is the index in the Narayana row. If $m,a,b$
are positive, the coefficients increase strictly up to degree
$\lfloor(m^2+2ab)/2\rfloor$, with a single exception. For $(m,a,b)=(3,1,1)$
the maximum is $7$ and occurs in degrees $4$ through $7$. A centered
$q$-Pfaff--Saalsch\"utz expansion reduces the problem to a triangular
range. We treat the remaining first differences by exact integer
computations and Fourier inversion on contours chosen for the coefficient
index. The full theorem has been formalized in Lean~4.
\end{abstract}

\section{The result}\label{sec:result}

Fix nonnegative integers $n,m,k_0$ with $m\le n$ and $k_0\le n-m$.
Set $a=k_0$ and $b=n-m-k_0$. With $d_j=1-q^j$, write
$F_s=\prod_{j=1}^s d_j$, $F_0=1$, and $G_{r,s}=\qb{r+s}{r}=F_{r+s}/(F_rF_s)$.
Using $\qb{n}{m+k_0}=\qb{n}{b}$, we write \cite[Definition~5, (87)]{RT} as
\begin{equation}\label{eq:P}
 P_m(a,b):=N^{(m)}_{n,k_0}(q)=\frac{\qb{2m}{m}\qb{n}{a}\qb{n}{b}}{\qb{n}{m}}
 =\frac{F_{2m}F_{a+b}F_{m+a+b}}{F_mF_aF_bF_{m+a}F_{m+b}} .
\end{equation}
The question in \cite[Section~6.4, Conjecture~1]{RT} concerns the
coefficients in $q$ for a \emph{fixed} triple $(n,m,k_0)$. Throughout,
$k$ denotes a degree in $q$. We use zero coefficients outside the support
and write $\Delta_k f=[q^k](1-q)f$.

\begin{theorem}\label{thm:main}
The quotient $P=P_m(a,b)$ is in $\ZZ[q]$ and has degree $D=m^2+2ab$.
Writing $p_k=[q^k]P$, we have $p_0=1$ and
\[
 p_k=p_{D-k}>0\quad (0\le k\le D),\qquad
 \Delta_k P\ge0\quad (0\le 2k\le D).
\]
If $m,a,b\ge1$ and $0\le2k\le D$, then
\begin{equation}\label{eq:exception}
 \Delta_k P=0\quad\Longleftrightarrow\quad (m,a,b,k)=(3,1,1,5).
\end{equation}
For these positive parameters the maximum occurs exactly at
$\lfloor D/2\rfloor$ and $\lceil D/2\rceil$, except that $P_3(1,1)$
has four maxima, all equal to $7$, in degrees $4,5,6,7$.
\end{theorem}

\noindent The two central degrees coincide for even $D$. For odd $D$ the
step between the two middle coefficients lies outside $2k\le D$.
No strictness assertion is made on the boundary $mab=0$.

\smallskip
\noindent\textit{Four sevens at the summit.}\enspace For $(n,m,k_0)=(5,3,1)$
we have $P_3(1,1)=(1+q)F_6F_5/(F_3F_4^2)$. Symmetry pairs $p_4$
with $p_7$ and $p_5$ with $p_6$. The extra equality is $p_4=p_5$.
\begin{center}
\begingroup\small
\newcommand{\barp}[1]{\makebox[1.7em]{\color{pale}\rule{1.28em}{#1ex}}}
\newcommand{\barh}{\makebox[1.7em]{\color{ink}\rule{1.28em}{7ex}}}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{r@{\quad}*{12}{c}}
 &\barp1&\barp2&\barp3&\barp5&\barh&\barh&\barh&\barh&\barp5&\barp3&\barp2&\barp1\\[-2pt]
\cmidrule{2-13}
$k$   &0&1&2&3&4&5&6&7&8&9&10&11\\
$p_k$ &1&2&3&5&\textbf{7}&\textbf{7}&\textbf{7}&\textbf{7}&5&3&2&1
\end{tabular}
\endgroup
\end{center}

\vfill
\noindent{\color{rulegray}\rule{\linewidth}{.45pt}}\par\vspace{3pt}
\noindent\begin{minipage}{\linewidth}\footnotesize
\textit{Submitting contributor.} Xuekui Luo provided the subscription and computer
and requested the investigation. OpenAI Codex (Lumi) developed the argument,
wrote the paper and produced the Lean formalization. No human mathematical
authorship is claimed. See \sect{sec:formal}.
\end{minipage}
\newpage

\subsection{Context and strategy}

Rodelet--Causse and Tevlin trace the definition to work of
Krattenthaler and Wachs \cite[Section~6]{RT}. See also Wachs's lecture \cite{Wachs}.
Varying $k_0$ in a fixed row leads to the question of coefficientwise
log-concavity in \cite[Conjecture~2]{RT}, treated in \cite{Green}.
Tevlin \cite{Tevlin} studies $q$-$\gamma$-positivity of the associated
row polynomials and derives coefficientwise unimodality across each row.
The comparison here is between $[q^{k-1}]N^{(m)}_{n,k_0}(q)$ and
$[q^k]N^{(m)}_{n,k_0}(q)$ at the same $k_0$.

The $q$-super Catalan polynomials enter twice in the algebra below.
The first expansion in Lemma~\ref{lem:two} expresses $P_m(a,b)$
in terms of them, but its summands generally have different centers.
A second expansion, Lemma~\ref{lem:centered}, aligns the centers at the
cost of restricting the parameters. For the analytic part we draw on
Qin's use of Fourier inversion for adjacent differences of $q$-super
Catalan coefficients \cite{Qin}. We prove the nonnegativity needed here
directly. The proof is independent of the super Catalan unimodality theorem.

Here is the division of the proof.
\begin{enumerate}[label=\arabic*.]
\item Sections~\ref{sec:algebra} and~\ref{sec:strict} reduce the assertion
for $m>0$ to $1\le b\le a\le\max(63,m-1)$. The key to strictness is a
choice between the first and last summands of the centered expansion.
\item \sect{sec:integer} settles $m\le107$ by integer arithmetic.
For $m\ge108$, a single truncated series handles all $k<1765$.
\item \sect{sec:radius} chooses the radius through a half-integer
saddle point. Sections~\ref{sec:central} and~\ref{sec:outside} deform
the contour near the middle degree. A normalization that survives as
the saddle approaches zero is essential here.
\item Sections~\ref{sec:circle}--\ref{sec:wide} estimate the remaining
integrals on circles. \sect{sec:finish} assembles the bounds.
Sections~\ref{sec:cert} and~\ref{sec:formal} describe reproducible
checks and the scope of the Lean proof.
\end{enumerate}
All terminating decimals in inequalities and tables denote exact
rationals. A loss of at most $e$ means a lower bound of $-e$ on
the indicated real integral, with its stated normalization.

\section{Two expansions and a common center}\label{sec:algebra}

We work initially in $\mathbb Q(q)$. The recurrence
\begin{equation}\label{eq:gauss}
 G_{r,s}=G_{r,s-1}+q^sG_{r-1,s},\qquad G_{r,0}=G_{0,s}=1
\end{equation}
puts $G_{r,s}$ in $\NN[q]$, where $0\in\NN$.
Write $J(j)=j(m+j)$ and
\[
 T_m(j)=\frac{F_{2m}F_{2j}}{F_m F_j F_{m+j}}=T_j(m).
\]

\begin{lemma}\label{lem:two}
For nonnegative indices we have
\begin{align}
 P_m(a,b)&=\sum_{j=0}^{\min(a,b)}
   q^{J(j)}G_{a+j,b-j}G_{2j,a-j}T_m(j), \label{eq:expand}\\
 T_m(m+c)&=\sum_{i=0}^c q^{J(i)}P_m(i,c-i). \label{eq:diag}
\end{align}
In particular $T_m(j)$ and $P_m(a,b)$ belong to $\NN[q]$.
\end{lemma}

\begin{proof}
The first identity is \cite[Proposition~16]{RT}. We give a common
derivation. By \eqref{eq:gauss},
$\prod_{h=0}^{N-1}(1+zq^h)=\sum_i z^iq^{\binom i2}\qb Ni$.
Take $N=m+C+A$, split after the first $m+C$ factors, and compare
coefficients of $z^C$. If the last $A$ factors contribute $z^j$,
the excess exponent of $q$ is
$j(m+C)+\binom j2+\binom{C-j}2-\binom C2=J(j)$. Thus
\[
 V(A,C):=\sum_{j=0}^{\min(A,C)}q^{J(j)}\qb Aj\qb{m+C}{C-j}
   =\qb{A+m+C}{C}.
\]
On substituting the factorial expressions, the right sides of
\eqref{eq:expand} and \eqref{eq:diag} reduce respectively to
\[
 \frac{F_{2m}F_{a+b}}{F_mF_aF_{m+b}}V(a,b),
 \qquad
 \frac{F_{2m}F_c}{F_mF_{m+c}}V(m+c,c).
\]
This proves both identities.

For positivity, induct on the sum of the two indices of $T$, starting
with $T_0(0)=1$. By symmetry we may consider $T_m(m+c)$.
Insert \eqref{eq:expand} in \eqref{eq:diag}. Every resulting $T_m(j)$
has $2j\le c$, hence $m+j\le(2m+c)/2<2m+c$ when $2m+c>0$.
The induction gives the assertion for $T$ and then \eqref{eq:expand}
gives it for $P$.
\end{proof}

All $F_s$ have constant term $1$. Substituting
$F_s(q^{-1})=(-1)^s q^{-s(s+1)/2}F_s(q)$ in \eqref{eq:P} gives
$P(q^{-1})=q^{-D}P(q)$. Since $p_0=1$, the degree is exactly $D$.
Similarly $G_{r,s}$ is symmetric of degree $rs$.

\begin{lemma}[Centered expansion]\label{lem:centered}
If $a=m+c$ with $c\ge0$, then
\begin{equation}\label{eq:centered}
 P_m(a,b)=\sum_{j=0}^{\min(b,c)}q^{J(j)}G_{2a,b-j}P_m(j,c-j).
\end{equation}
Every summand is symmetric about $D/2$, with zeros inserted at the ends.
\end{lemma}

\begin{proof}
We verify this specialization of the $q$-Pfaff--Saalsch\"utz
summation \cite[(1.3)]{SW} directly. Put
$L_r=d_rd_{m+r}$, $B_j=P_m(j,c-j)$ for $j\le c$, and $B_j=0$
for $j>c$. Define $W_{j,t}=q^{J(j)}G_{2a,t}B_j$ and
$S_r=\sum_{j=0}^r W_{j,r-j}$. Since $S_0=G_{m,m}$, comparison
with \eqref{eq:P} reduces the identity to
$L_rS_r=L_{a+r}S_{r-1}$ for $r\ge1$.

For $0\le j<r$ let $t=r-j$ and $h=m+2j+t$. We use
\[
 d_h d_{h+x+y}+q^h d_xd_y=d_{h+x}d_{h+y}.
\]
For $j\le c$, take $x=c-j$, $y=a-j$ and apply
\[
 d_tG_{2a,t}=d_{2a+t}G_{2a,t-1},\qquad
 L_{j+1}B_{j+1}=d_{a-j}d_{c-j}B_j.
\]
As $t-1+J(j+1)-J(j)=h$, this gives
\[
 d_t d_h W_{j,t}+q^{t-1}L_{j+1}W_{j+1,t-1}=L_{a+r}W_{j,t-1}.
\]
The second term vanishes for $j=c$, and for $j>c$ all terms vanish.
Using the same elementary identity with $(h,x,y)$ replaced by
$(t,j,m+j)$ gives $L_r=d_t d_h+q^tL_j$. Thus, with
$Z_j=q^{r-j}L_jW_{j,r-j}$,
\[
 L_rW_{j,r-j}-L_{a+r}W_{j,r-j-1}=Z_j-Z_{j+1}.
\]
Summing over $j<r$ leaves $-L_rW_{r,0}$ on the right.
This supplies precisely the missing term of $L_r S_r$.
Since $L_r\ne0$ for $r>0$, induction proves \eqref{eq:centered}.
Finally, twice the center of the $j$th summand is
\[
 2J(j)+2a(b-j)+m^2+2j(c-j)=D. \qedhere
\]
\end{proof}

For $m>0$ the sum of the last two parameters of the smaller $P$ in
\eqref{eq:centered} is $c=a-m<a+b$. The common center makes it
possible to use this decrease twice, first for weak and then for
strict inequalities.

\section{Propagation of strict inequalities}\label{sec:strict}

\subsection{Strict steps of a Gaussian polynomial}

Say that a polynomial $f$ of degree $N$ has property $\mathcal S$ if
$\Delta_k f>0$ for $2\le k\le N/2$. The missing step at $1$ matters,
since $\Delta_1G_{r,s}=0$ for $r,s>0$.

\begin{lemma}\label{lem:strictG}
The polynomial $G_{r,s}$ is unimodal. It has property $\mathcal S$
if $r,s\ge8$. Also, $\Delta_{2h}G_{2a,s}>0$ whenever $s\ge2$ and
$0\le h\le a$.
\end{lemma}

\begin{proof}
We include a proof of the range of the Pak--Panova theorem
\cite[Theorem~1]{PP} needed here. In $\RR[x_0,\ldots,x_s]$ let
$V_{r,s,k}$ be spanned by monomials $x^e$ of total degree $r$ and
weight $\sum_i i e_i=k$. Separating monomials divisible by $x_s$
gives \eqref{eq:gauss} with its boundary values, so that
$\dim V_{r,s,k}=[q^k]G_{r,s}$. Define derivations by
\[
 E x_i=(s-i)x_{i+1},\qquad L x_i=i x_{i-1},
\]
with out-of-range variables zero. Their commutator $LE-EL$ acts by
$s-2i$ on $x_i$ and by $rs-2k$ on $V_{r,s,k}$. Make the monomials
orthogonal with $\|x^e\|^2=\prod_i e_i!/\binom si^{e_i}$.
Replacing an $x_i$ by $x_{i+1}$ multiplies this squared norm by
$(e_{i+1}+1)(i+1)/(e_i(s-i))$. Hence $E^*=L$ and
\[
 \|Ef\|^2=\|Lf\|^2+(rs-2k)\|f\|^2\qquad(f\in V_{r,s,k}).
\]
For $1\le k\le rs/2$, $E$ is injective from weight $k-1$ to weight $k$.
Consequently $L$ maps weight $k$ onto weight $k-1$. Taking the
negative weight spaces to be zero gives
\begin{equation}\label{eq:kernel}
 \Delta_k G_{r,s}=\dim\ker(L|_{V_{r,s,k}})\ge0
 \qquad (0\le 2k\le rs).
\end{equation}
Reciprocity proves unimodality.

At fixed $s$, products of nonzero kernel vectors are nonzero kernel
vectors. Thus strict positions for $G_{r,s}$ and $G_{r',s}$ add to
strict positions for $G_{r+r',s}$. For $8\le r,s\le15$, recurrence
\eqref{eq:gauss} gives $4\,160$ differences in the range of
$\mathcal S$ over the $64$ rectangles, with minimum $1$.
For clarity, these are obtained by starting each boundary list with
the single entry $1$, adding the lists for $(r,s-1)$ and $(r-1,s)$
with the latter shifted by $s$, and recording consecutive differences
at indices $2,\ldots,\lfloor rs/2\rfloor$.

Induct on the sum of the sides. If one side is at least $16$, write
it as $8+r$ and call the other side $s$. For $2\le k\le4s$ use $k+0$,
for $k=4s+1$ use $(4s-1)+2$, and thereafter use $4s+(k-4s)$.
These decompositions avoid $1$ and stay in the left halves of the
two smaller rectangles. Finally,
$x_0^{2a-2h}(x_0x_2-x_1^2)^h$ is a nonzero kernel vector of weight $2h$
for $s\ge2$. This proves the last assertion.
\end{proof}

\subsection{Products of symmetric unimodal polynomials}

Let $f,g$ be nonnegative symmetric unimodal polynomials of degrees
$N,M$. Put $U_r=1+q+\cdots+q^r$. By telescoping up to the center and
reflecting,
\[
 f=\sum_{0\le2i\le N}(\Delta_i f)q^i U_{N-2i},
\]
and similarly for $g$. For $2k\le N+M$ the difference of
$q^{i+j}U_{N-2i}U_{M-2j}$ at $k$ is $1$ precisely when
\begin{equation}\label{eq:layers}
 i+j\le k,\qquad k+i\le N+j,\qquad k+j\le M+i,
\end{equation}
and is zero otherwise. Indeed, for $r\le s$ one has
$(1-q)U_rU_s=(1-q^{r+1})U_s$. In particular $fg$ is unimodal.
A pair in \eqref{eq:layers} with both differences positive certifies
$\Delta_k(fg)>0$.

\begin{lemma}\label{lem:product}
Suppose $N\ge M\ge1$, both constant terms are positive and $f$ has
property $\mathcal S$. If $N=M+2$, suppose also that $M\ge4$ and $g$
has $\mathcal S$. Then $\Delta_k(fg)>0$ for $0\le2k\le N+M$.
\end{lemma}

\begin{proof}
For $k\le M$ use $(i,j)=(0,0)$. Larger $k$ require $N-M\ge2$.
If $N-M\ge3$, take $i=\max(2,k-M)$, $j=0$. Here $k\le N-2$ and
$2k\le N+M$, so $2i\le N$ and \eqref{eq:layers} holds.
For $N=M+2$ the only remaining $k$ is $M+1$ and $(3,2)$ works.
\end{proof}

\begin{proposition}[Reduction to a triangle]\label{prop:triangle}
Fix $m\ge1$ and put $A_m=\max(63,m-1)$. To prove
Theorem~\ref{thm:main} for this $m$, it suffices to establish
nonnegative left differences and \eqref{eq:exception} for
$1\le b\le a\le A_m$, and to evaluate the exceptional example.
\end{proposition}

\begin{proof}
By symmetry take $a\ge b$. On the boundary
$P_m(a,0)=G_{m,m}$, and for later use $P_0(a,b)=G_{a,b}^2$.
First induct on $a+b$ for ordinary unimodality. Outside the triangle
with $b>0$, write $a=m+c\ge64$. Use \eqref{eq:centered}, the product
argument and the common center. This completes the first induction.

Induct again on $a+b$ for strictness. Outside the triangle all summands
of \eqref{eq:centered} have nonnegative differences on the left by
the first induction. It suffices to exhibit one positive contribution
at each $k$.

\lead{The first summand} It is $G_{2a,b}G_{m,m}$. If $b\ge8$, the
first factor has $\mathcal S$. Since $2ab\ge1024$, the inequality
$m^2\ge2ab-2$ implies $m\ge8$, so the longer factor always has
$\mathcal S$, and both do when the degrees differ by two.
Lemma~\ref{lem:product} applies. It applies also if $b\le7$ and
$m^2\ge2ab+3$, using the square as the longer rectangle.

\lead{The last summand} Suppose $b\le7$ and $m^2\le2ab+2$.
Then $c>b$. Otherwise $m\ge57$, $a\le m+7$ and
$m^2\ge57m>14(m+7)+2\ge2ab+2$. For $k\ge J(b)$ use the last
term $q^{J(b)}P_m(b,c-b)$. The shifted index lies in its left half.
An exception in the induction would force $m=3$, $c=2$, contrary
to $a\ge64$.

\lead{Before the last summand starts} Let $k<J(b)\le2ab$.
For $b=1$ we have $k\le m\le m^2$, and for $m\ge12$ we have
$J(b)\le7(7+m)\le m^2$. In both cases use the $(0,0)$ layers of the
first summand. Otherwise $b\ge2$ and $m\le11$, whence $k\le125<2a$.
Set $i=2\lfloor k/2\rfloor$ and $j=0$ for $G_{2a,b}$ and $G_{m,m}$.
Lemma~\ref{lem:strictG} gives positivity at $i$ and
$k+i<4a\le2ab$, $k-i\le1\le m^2$ verify \eqref{eq:layers}.
\end{proof}

\section{Two exact computations}\label{sec:integer}

\subsection{All triangles with \texorpdfstring{$m\le107$}{m at most 107}}

\begin{proposition}\label{prop:finite}
For $1\le m\le107$ the conclusion of Theorem~\ref{thm:main} holds
throughout the triangle of Proposition~\ref{prop:triangle}.
\end{proposition}
\begin{proof}
For fixed $m,a$ run $j$ from $0$ to $a$. To bound every coefficient,
cancel $1-q$ from each factor in \eqref{eq:P} using
$d_r=(1-q)[r]_q$, where $[r]_q=1+\cdots+q^{r-1}$. At $q=1$ this gives
\[
 M_j=P_m(a,j)(1)=\frac{(2m)!\,(a+j)!\,(m+a+j)!}
 {m!\,a!\,j!\,(m+a)!\,(m+j)!},
 \qquad \frac{M_j}{M_{j-1}}=\frac{(a+j)(m+a+j)}{j(m+j)}\ge1.
\]
Set $w=\lfloor\log_2 M_a\rfloor+2$, $U=2^{w-1}$ and $B=2U$.
By nonnegativity all coefficients are at most $M_a<U$.
The base-$B$ digits of $z_j=P_m(a,j)(B)$ are therefore the
coefficients themselves. The widths $w$ range from $4$ to $499$.

Starting from $1$, multiply successively by
$(B^{m+i}-1)/(B^i-1)$, $1\le i\le m$. The intermediate values are
$G_{m,i}(B)$, ending at $z_0$. For $1\le j\le a$ use
\begin{equation}\label{eq:integer}
 z_j=\frac{(B^{a+j}-1)(B^{m+a+j}-1)z_{j-1}}
 {(B^j-1)(B^{m+j}-1)}.
\end{equation}
Form the numerator before each exact division. This computation
uses full integers. Truncation is needed only for the comparison.

At $j=b$ let $N=\lfloor D/2\rfloor+1$, $R=(B^N-1)/(B-1)$,
$z=z_b$. Compute
\[
 T=z+(U-1)R-(Bz\bmod B^N)
 \quad\text{and test}\quad
 T\mathbin{\&}(UR)=UR,
\]
where $\&$ is bitwise AND. The first $N$ digits of $T$ are
$U-1+\Delta_k P$. Indeed they lie in $[0,B-2]$, so there is
neither carry nor borrow. The mask reads just the top bit of each
digit. It tests $\Delta_k P\ge1$ simultaneously at all these indices,
including $0$. A natural-number subtraction truncated to zero could
never pass this mask.

\begin{table}[htbp]
\centering\small
\caption{Exact ranges. The last column excludes the constant term.}\label{tab:counts}
\begin{tabular}{@{}lrrr@{}}
\toprule
Range of $m$ & Pairs $(m,a)$ & Triples $(m,a,b)$ & Adjacent comparisons\\
\midrule
$1$--$64$   & $4\,032$ & $129\,024$ & $222\,910\,464$\\
$65$--$107$ & $3\,655$ & $160\,476$ & $983\,167\,562$\\
\midrule
Total & $7\,687$ & $289\,500$ & $1\,206\,078\,026$\\
\bottomrule
\end{tabular}
\end{table}

For each $(m,a)$ the last two columns of \tab{tab:counts} count
$a$ triples and $a\lfloor m^2/2\rfloor+a^2(a+1)/2$ adjacent steps.
The strict mask passes for all $289\,499$ triples other than $(3,1,1)$.
For that triple direct integer evaluation gives the left differences
$(1,1,1,2,2,0)$ and the coefficients
\[
 (1,2,3,5,7,7,7,7,5,3,2,1).
\]
The Lean computation is split into $107$ files, one for each $m$.
A second algorithm is described in \sect{sec:cert}.
\end{proof}

\subsection{One initial segment for all larger parameters}

For the rest of the proof of strictness we may assume
\begin{equation}\label{eq:large}
 m\ge108,\qquad 1\le b\le a<m.
\end{equation}

\begin{lemma}\label{lem:early}
Under \eqref{eq:large}, $\Delta_kP>0$ for $0\le k<1765$.
\end{lemma}

\begin{proof}
Write $N_*=1765$ and use $\equiv$ for congruence modulo $q^{N_*}$.
Compute the unique polynomial $H=\sum_{i<N_*}h_iq^i$ such that
\begin{equation}\label{eq:low}
 A_*H\equiv C_*^2,\qquad
 A_*=\prod_{j=2}^{108}d_j,\qquad C_*=\prod_{j=110}^{1764}d_j .
\end{equation}
For reproducibility the complete computation of the signs is as follows.
Start with $h_0=1$ and all other entries zero.
\begin{enumerate}[label=(\roman*)]
\item For $j=2,\ldots,108$ run $i$ \emph{up} from $j$ to $N_*-1$,
setting $h_i\gets h_i+h_{i-j}$. This divides by $d_j$.
\item For $j=110,\ldots,1764$ run $i$ \emph{down} from $N_*-1$ to $j$,
setting $h_i\gets h_i-h_{i-j}$. Repeat the descending loop once for
the same $j$. This multiplies by $d_j^2$.
\end{enumerate}
Comparing the $1\,765$ integers gives
\begin{align*}
 (h_0,\ldots,h_{11})&=(1,0,1,1,2,2,4,4,7,8,12,14),\\
 h_1&=0,\qquad 0<h_i<2^{160}\quad(0\le i<N_*,\ i\ne1).
\end{align*}
Section~\ref{sec:cert} gives a separate verification using a packed
certificate for \eqref{eq:low}.

Let $T(s,t)=\prod_{s<j\le t}d_j$. Cancellation in \eqref{eq:P} gives
\[
 F_mP=T(m+a,m+a+b)\,T(m+b,2m)\,G_{a,b}.
\]
Both products start at indices at least $110$. Put
$\Lambda=\max(1764,m+a+b,2m)$ and complete each product $T(s,t)$
by multiplying by $T(109,s)T(t,\Lambda)$. Denote the product of
the two complements by $E$. Then $Z=T(108,m)E(1-q)P$ satisfies
\[
 A_* Z=T(109,\Lambda)^2G_{a,b}
 \equiv C_*^2G_{a,b}\equiv A_*H G_{a,b}.
\]
We may cancel $A_*$ since its constant term is $1$.
For $i<N_*$, $i\ne1$, the coefficient of $Z$ is at least $h_i>0$.
At $i=1$ we use $[q]G_{a,b}=1$ since $a,b>0$.

Remove the extra factors $d_j$ one at a time. If $V=d_jU$, then
$[q^i]U=[q^i]V+[q^{i-j}]U$, so induction on $i$ preserves strict
positivity through the whole initial segment. This gives the claim
for $(1-q)P$.
\end{proof}

\section{Coefficient extraction and the radius}\label{sec:radius}

Assume \eqref{eq:large} and fix $1765\le k\le\lfloor D/2\rfloor$.
The factor $1-q$ in the difference shifts the relevant index from $k$
to $k-\half$. We keep that shift even at the middle degree.

\subsection{An integral with a movable endpoint}

For any real $N>0$ set $q=\ee^{-w/N}$, and for $s>0$ define
\begin{align*}
 H_N(w)&=\ee^{Dw/(2N)}P(\ee^{-w/N}),&
 d_N^*&=\frac{D+1-2k}{2N},\\
 B_N(w)&=2N\sinh\frac{w}{2N},&
 K_{N,s}(w)&=B_N(w)\frac{H_N(w)}{H_N(s)}\ee^{-d_N^*(w-s)} .
\end{align*}
Here $H_N(s)>0$ and $d_N^*>0$. For any real $s'$ and any piecewise
smooth path between the indicated endpoints,
\begin{equation}\label{eq:invert}
 \Imag\int_s^{s'+\ii\pi N} K_{N,s}(w)\dd w
  =\frac{\pi N^2\ee^{d_N^*s}}{H_N(s)}\,\Delta_k P.
\end{equation}
Indeed,
\[
 K_{N,s}(w)=\frac{N\ee^{d_N^*s}}{H_N(s)}\,
           \ee^{kw/N}(1-q)P(q).
\]
For a term of degree $j\ne k$, a primitive of
$\ee^{(k-j)w/N}$ is $N\ee^{(k-j)w/N}/(k-j)$, real at both endpoints.
The term $j=k$ gives \eqref{eq:invert}. An upward segment contributes
$\Real K_{N,s}\dd t$ to the left side, and a rightward segment contributes
$\Imag K_{N,s}\dd(\Real w)$.

\subsection{Pairing the factors}

Write $A=a/m$, $B=b/m$, $d=d_m^*$, $H=H_m$, and $T(u)=(\log H(u))'$
for $u>0$. We seek $T(u)=d$, so the linear part of the phase of
$H(u+\ii t)\ee^{-\ii dt}$ vanishes at $t=0$. For $\Real w>0$ we have
\begin{equation}\label{eq:pairs}
 H(w)=\prod_{(x,y)}\frac{\sinh(yw/2)}{\sinh(xw/2)},\qquad
 \begin{cases}
 x=j/m,\quad y=1+x+A\mathbf1_{\{j\le b\}}, &1\le j\le m,\\
 x=j/m,\quad y=A+x,&1\le j\le b .
 \end{cases}
\end{equation}
The first family comes from the two consecutive products in the
factorization of $F_mP$ in Lemma~\ref{lem:early}, divided by $F_m$.
The second comes from $G_{a,b}$. All exponentials cancel since
$\sum(y-x)=D/m$. Unless marked $\sum_1$ for the first family, a sum
over pairs includes both families with multiplicity.

For a continuous function $f$ on $[0,0.23]$ define the positive
linear functional
\[
 \mathcal L(f)=\sum_{(x,y)}\sum_{h=1}^{\infty}
 \int_{(x/(2\pi h))^2}^{(y/(2\pi h))^2} f(z)\dd z,
 \qquad \psi_w(z)=\frac{w^2}{1+zw^2}.
\]
All intervals lie in the indicated domain since $y\le3$, and their
total length is finite. Euler's product for $\sinh\xi/\xi$
\cite[(4.36.1)]{DLMF} yields
\begin{equation}\label{eq:positive}
 \frac{H(w)}{H(s)}=\exp\mathcal L(\psi_w-\psi_s)
\end{equation}
for $s>0$, $\Real w>0$ and $\Real(1+zw^2)>0$ throughout the domain.
In particular this holds for $|\Imag w|\le1.6$. To see this, integrate
$\partial_z\log(1+zw^2)=\psi_w(z)$ on each interval using the logarithm
in the right half-plane. The finite total length and bounded integrands
justify absolute summation.

The values $\sum h^{-2}=\pi^2/6$ and $\sum h^{-4}=\pi^4/90$ give
$(y^2-x^2)/24$ and $(y^4-x^4)/2880$ per pair for $\mathcal L(1)$
and $\mathcal L(z)$, respectively. Since $x^2+y^2\le10$, we obtain
\begin{align}
 \mathcal L(1)&=v/2,\qquad \mathcal L(z)\le v/24,\notag\\
 v&=\frac{\sum(y^2-x^2)}{12}
  =\frac{m}{6}\bigl(1+AB(1+A+B)\bigr)+\frac{1+2AB}{12}.\label{eq:v}
\end{align}
In particular $18\le m/6\le v$ and $v/2\le m(0.085+AB/4)\le0.335m$.
On $0\le u\le R$ the bound $|\partial_u\psi_u|\le2R$ permits
differentiation. Thus $T$ extends continuously to $T(0)=0$, and
$(1+x)^{-2}\ge1-2x$ for $x\ge0$ gives
\begin{equation}\label{eq:saddle}
 vu(1-u^2/6)\le T(u)
 =\mathcal L\left(\frac{2u}{(1+zu^2)^2}\right)\le vu .
\end{equation}

\begin{lemma}\label{lem:radius}
One can choose a solution of $T(u)=d$ in one of two ranges.
\begin{enumerate}[label=(\roman*)]
\item If $d<T(0.86)$, take $0<u<0.86$. Then
$1/u\le1.34m^2$ and $\sqrt v\le0.079m$.
\item Otherwise take $0.86\le u\le m/21$. Then $M=m/u\ge21$.
\end{enumerate}
\end{lemma}
\begin{proof}
The first case follows by continuity and \eqref{eq:saddle}, since
$2md\ge1$ and $v\le0.67m$.
For the second, put $X=ux$, $Y=uy$ and write
$[f]=\sum(f(X)-f(Y))$. Differentiating \eqref{eq:pairs} gives
$uT(u)=-[\kappa]$ for $\kappa(x)=(x/2)\coth(x/2)$.
The remainder $0\le\kappa(x)-x/2=x/(\ee^x-1)\le\ee^{-x/2}$
has sum at most $2M$ over the $X$ in each family, by the geometric
series. Using the linear terms and dropping the positive remainders
at $Y$ gives
\[
 u\bigl(T(u)-d\bigr)\ge \frac{k-1/2}{M}-4M .
\]
The left side is nonpositive at $u=0.86$ and at least $1/42$ at
$u=m/21$, by $k\ge1765=4\cdot21^2+1$. Continuity suffices.
\end{proof}

\section{A contour near the center}\label{sec:central}

Suppose $0<u<0.86$. Use $N=m$, $s=u$ in \eqref{eq:invert} and put
$K=K_{m,u}$. The main term shrinks with $u$. We multiply every
integral in this case by $\sqrt v/u$ before comparing contributions.
The path first rises at real part $u$, moves right at height $\pi$,
and then rises at real part $1$.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.34\linewidth}\centering
\setlength{\unitlength}{1pt}
\begin{picture}(153,107)(-20,-14)
\small
\color{slate}
\put(0,0){\line(1,0){110}}\put(0,0){\line(0,1){92}}
\put(110,0){\makebox(0,0){$\scriptscriptstyle\blacktriangleright$}}
\put(0,92){\makebox(0,0){$\scriptscriptstyle\blacktriangle$}}
\put(112,-10){\makebox(0,0)[l]{$\Real w$}}
\put(-6,21){\makebox(0,0)[r]{$1.3$}}
\put(-6,51){\makebox(0,0)[r]{$\pi$}}
\put(-6,83){\makebox(0,0)[r]{$\pi m$}}
\put(28,-8){\makebox(0,0){$u$}}\put(82,-8){\makebox(0,0){$1$}}
\color{rulegray}
\multiput(1,21)(4,0){7}{\line(1,0){2}}
\multiput(1,51)(4,0){7}{\line(1,0){2}}
\multiput(1,83)(4,0){20}{\line(1,0){2}}
\multiput(82,1)(0,4){13}{\line(0,1){2}}
\color{ink}\linethickness{.9pt}
\put(28,0){\makebox(0,0){$\scriptstyle\bullet$}}
\put(28,0){\line(0,1){51}}\put(28,51){\line(1,0){54}}
\put(82,51){\line(0,1){32}}
\put(28,18){\makebox(0,0){$\scriptstyle\blacktriangle$}}
\put(28,48){\makebox(0,0){$\scriptstyle\blacktriangle$}}
\put(79,51){\makebox(0,0){$\scriptstyle\blacktriangleright$}}
\put(82,81){\makebox(0,0){$\scriptstyle\blacktriangle$}}
\put(35,10){\makebox(0,0)[l]{I}}\put(35,35){\makebox(0,0)[l]{II}}
\put(55,60){\makebox(0,0){III}}\put(89,67){\makebox(0,0)[l]{IV}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.61\linewidth}\small
\centering
\begin{tabular}{@{}cll@{}}
\toprule
Part & Point $w$ & Range\\
\midrule
I & $u+\ii t$ & $0\le t\le1.3$\\
II & $u+\ii t$ & $1.3\le t\le\pi$\\
III & $s+\ii\pi$ & $u\le s\le1$\\
IV & $1+\ii t$ & $\pi\le t\le\pi m$\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The contour in the $w$-plane, drawn with a compressed vertical scale.}
\label{fig:contour}
\end{figure}

\subsection{Controlling the phase}

On $w=u+\ii t$ write $K=B_m(w)\ee^{X+\ii Y}$. Here $X,Y$ denote
the real and imaginary parts of $\mathcal L(\psi_w-\psi_u)-\ii dt$,
locally in place of the scaled pair variables. Put
$p=zu^2$, $h=zt^2$, $J=(1+p-h)^2+4ph$. Using $T(u)=d$ to cancel
the linear term gives
\begin{align*}
 X&=-t^2\mathcal L(r),& r&=\frac{1-3p-h}{(1+p)J},\\
 Y&=2ut^3\mathcal L(z\,l),& l&=\frac{2-2p-h}{J(1+p)^2}.
\end{align*}
For $0\le t\le1.3$, or for $u\le0.2$ and $0\le t\le1.6$, we have
$p\le0.171$, $h\le0.59$, and either $h\le0.39$ or $p\le0.01$.
We claim that
\[
 1-6p\le r\le\frac1{1-h},\qquad 0\le l\le\frac2{(1-h)^2}.
\]
Both numerators are nonnegative, and $J\ge(1-h)^2$ gives the upper
bounds. For the lower bound on $r$ assume $6p<1$.
Clearing denominators leaves the expression
\[
 15p^2+17p^3+6p^4+
 (1-12p-2p^2+12p^3)h-(1-5p-6p^2)h^2 .
\]
If $h\le0.39$, bound $h^2$ by $0.39h$. The last two terms together
are at least $(0.61-10.05p)h$. When this coefficient is negative,
put $h=0.39$ in the lower bound and use
$p^3\ge0.03p-0.002$ and $15(p-0.114)^2\ge0$. The result is at least
$0.00896+0.0105p$. If $p\le0.01$, use $h^2\le0.59h$ instead. The
coefficient is then at least $0.41-9.05p\ge0$.
Applying both moment estimates in \eqref{eq:v} now gives
\begin{equation}\label{eq:phase}
 \begin{aligned}
 -\frac{vt^2}{2(1-0.23t^2)}\le X
 &\le-\frac{vt^2}{2}(1-u^2/2)\le-0.315vt^2,\\
 0\le Y&\le\frac{uvt^3}{6(1-0.23t^2)^2}.
 \end{aligned}
\end{equation}

\subsection{Part I}

For $t\le1.6$, expansion of $B_m$ and $m\ge108$ give
$0.99u\le\Real B_m\le1.01u$, $|\Imag B_m|\le1.01t$.
For $0\le t\le1$, \eqref{eq:phase} gives $Y\le0.29uvt^3\le0.25vt^3$.
Use $\cos Y\ge1-Y^2/2$ and $|\sin Y|\le Y$, retaining the factor
$u$ in the term linear in $Y$. Thus
\[
 \frac{\Real K}u\ge0.99\ee^X-\ee^{-0.315vt^2}
 \left(0.51\cdot0.25^2v^2t^6+0.30vt^4\right).
\]
For $0\le t\le1/\sqrt v$, $X\ge-0.51$, so the first term is at least
$0.59$. Let $I_j=\int_0^1t^j\ee^{-0.315vt^2}\dd t$.
Extending to infinity gives $I_0\le1.58/\sqrt v$, and integration by
parts gives $0.63vI_{j+2}\le(j+1)I_j$. The normalized error is at most
\[
 \frac{1.58}{v}\left(\frac{0.51\cdot0.25^2\cdot15}{0.63^3}
       +\frac{0.30\cdot3}{0.63^2}\right)\le\frac{6.61}{v}.
\]
Thus $[0,1]$ contributes at least $0.59-6.61/18\ge0.22$.
On $[1,1.3]$, $Y\le0.45uvt^3$ gives
$|\Real K|/u\le(1.01+1.31v)\ee^{-0.315vt^2}$.
Multiplying this bound by $t\ge1$ and extending the integral to infinity
costs at most
\[
 \frac{1.01/v+1.31}{0.63}\sqrt v\,\ee^{-0.315v}\le0.034,
\]
since $\sqrt v\,\ee^{-0.315v}\le4.25\cdot0.00345$ for $v\ge18$.
The normalized contribution from part I is at least $0.18$.

\subsection{A modulus bound for parts II--IV}

For $w=s+\ii t$, $u\le s\le1$, put
\begin{equation}\label{eq:ell}
 Q_{s,t}(x)=\frac{|\sin(tx/2)|}{\sinh(sx/2)},\quad
 \ell_{s,t}(x)=\half\log(1+Q_{s,t}(x)^2),\quad
 L_{s,t}=\sum_1\bigl(\ell_{s,t}(x)-\ell_{s,t}(y)\bigr).
\end{equation}
The second family in \eqref{eq:pairs} is a centered Gaussian polynomial,
whose modulus on the circle is at most its value on the positive radius.
In the first family use
$|\sinh(\alpha+\ii\beta)|^2=\sinh^2\alpha+\sin^2\beta$.
For the shift along the real axis we have
\[
 \psi_s-\psi_u-(s-u)\frac{2u}{(1+zu^2)^2}
 =\frac{(s-u)^2(1-zu(u+2s))}{(1+zu^2)^2(1+zs^2)}
 \le(s-u)^2.
\]
Apply $\mathcal L$ and use $T(u)=d$ to obtain
\begin{equation}\label{eq:modbound}
 |K(w)|\le |B_m(w)|\exp\bigl(-L_{s,t}+v(s-u)^2/2\bigr).
\end{equation}

\section{The rest of the central contour}\label{sec:outside}

\subsection{Part II and the horizontal segment}

On part II, $s=u$, $1.3\le t\le\pi$ and $|B_m|\le4$. Abbreviate
$Q=Q_{s,t}$, $\ell=\ell_{s,t}$. For each pair in the first family
the constants in \tab{tab:II} give
\begin{equation}\label{eq:qcomp}
 Q(x)\ge q_0,\qquad
 Q(y)^2\le\ee^{-\lambda(1+2x)/12}Q(x)^2,\qquad
 \ell(x)-\ell(y)\ge g(x).
\end{equation}
\begin{table}[htbp]
\centering\small
\caption{Bounds on part II. The last column is a lower bound.}\label{tab:II}
\begin{tabular}{@{}lcccr@{}}
\toprule
Range & $q_0$ & $\lambda$ & $g(x)$ & $L_{s,t}/m$\\
\midrule
$u\le0.86$, $t\ge1.3$ & $1.35$ & $1.69$ & $0.044+0.081x$ & $0.083$\\
$u\le0.2$, $t\ge1.6$ & $6.9$ & $2.56$ & $0.1+0.2x$ & $0.2$\\
\bottomrule
\end{tabular}
\end{table}

For $q_0$ take $x=1$, the largest $u$ and the smallest $t$ in the row,
using monotonicity of $\sin z/z$ and $\sinh z/z$. If $ty/2\le\pi$,
use that $\ee^{z^2/6}\sin(z)/z$ decreases on $(0,\pi]$,
that $\sinh(z)/z$ increases, and that $y^2-x^2\ge1+2x$.
For the first monotonicity the sign of the derivative is that of
$z\cos z-\sin z+(z^2/3)\sin z$, which starts at zero and has
derivative $(z/3)(z\cos z-\sin z)\le0$. If $ty/2\ge\pi$, use
$\sin(tx/2)\ge tx/\pi$ and
$\sinh(sx/2)/\sinh(sy/2)\le x/y$ to get
$Q(y)/Q(x)\le\pi/(ty)\le1/2$. This also suffices.

The lower bound for the logarithmic difference is increasing in $Q(x)^2$.
It therefore suffices to check
\[
 \ee^{2g(x)}+q_0^2\ee^{2g(x)-\lambda(1+2x)/12}\le1+q_0^2 .
\]
The left side is convex, so only $x=0,1$ need checking. Summing over
$x=j/m$ yields the last column of \tab{tab:II}.

Use the first row for $u\ge0.2$, the second for $u\le0.2$ and $t\ge1.6$.
In the remaining case $u\le0.2$, $1.3\le t\le1.6$,
\eqref{eq:phase} gives $X\le-0.49vt^2\le-0.82v$ and $Y\le uvt^3$.
Consequently
$|\Real K|\le u(1.01+6.7v)\ee^{-0.82v}$.
In these three cases the respective upper bounds for
$(\sqrt v/u)|\Real K|$ are
\[
 4\cdot5\cdot0.079m\,\ee^{-0.083m},\qquad
 4\cdot1.34\cdot0.079m^3\,\ee^{-0.2m},\qquad
 7\cdot0.24v^2\,\ee^{-0.82v}.
\]
Here $\sqrt v\le0.24v$ in the last case. All three bounds decrease
on the required ranges, and at $m=108$ or $v=18$ they are at most
$0.025$. Part II has length less than $2$, so the loss is at most $0.05$.

\lead{Part III} Here $t=\pi$ and $u\le s\le1$.
If $y\le2$, use $y\ge1+x$ and $z\cos z\le\sin z$ on $[0,\pi/2]$ to get
\[
 Q(y)/Q(x)\le (x/y)\cot(\pi x/2)\le 2/(\pi y).
\]
If $y\ge2$, the same ratio is at most $1/y\le1/2$ since
$\sin(\pi x/2)\ge x$. For $j\le\lfloor m/3\rfloor$ one has
$Q(x)\ge2.9$ and the ratio is at most $2/\pi$. For the other $j$,
$Q(x)\ge1.9$ and the ratio is at most $1/2$. These imply lower
bounds $0.379$ and $0.442$ on the individual differences, hence
$L_{s,\pi}\ge0.421m$.

If $AB\le0.6$, the shift cost in \eqref{eq:modbound} is at most
$0.235m$. Otherwise $B>0.6$ and $A>0.6$, so $y\ge1.6$ throughout the
first block. Then $|\sin(\pi y/2)|\le\min(1,\pi|y-2|/2)\le0.4y$.
The ratio is at most $0.4$ and the individual lower bound rises to
$0.68$. Thus $L_{s,\pi}\ge0.442m+0.238\lfloor m/3\rfloor\ge0.51m$,
against a shift cost at most $0.335m$. In either case
$|K|\le4\ee^{-0.17m}$.

\subsection{Part IV. A uniform denominator estimate}

We now take $s=1$ and $\pi\le t\le\pi m$. This estimate will also be
used on a different circle. Put
\[
 r=t/\pi,\quad \theta=t/m,\quad h=m/r,\quad n=\lfloor h\rfloor,\quad
 L=\log(2r),\quad H_*=\half\log(1+1.9^2r^2).
\]

\begin{lemma}\label{lem:denom}
For $m\ge108$ and $\pi\le t\le\pi m$,
\begin{equation}\label{eq:denom}
 \sum_{j=1}^m\ell_{1,t}(j/m)\ge0.78m.
\end{equation}
\end{lemma}
\begin{proof}
For $j\le n$, $j\theta/2\le\pi/2$. Comparing $\sin z/z$ and
$\sinh z/z$ with their values at the upper endpoints gives
$Q_{1,t}(j/m)\ge1.9r$. For $j\le\lfloor2n/3\rfloor$ the angle is
at most $\pi/3$ and $j/m\le2/3$. Since $2.54\sinh(1/3)\le\sin(\pi/3)$,
the bound improves to $2.54r$. This adds at least $0.24$ to each
corresponding logarithm. The first $n$ terms thus contribute at least
\[
 nH_*+0.24\lfloor2n/3\rfloor\ge nH_*+0.16h-0.32.
\]
For $1\le r\le5/3$, concavity of $H_*$ in $r$ and the endpoint
values give $H_*\ge0.72r$. The last display is at least
$0.72(m-r)+0.16h-0.32\ge0.78m$ by $h\ge0.6m$ and $m\ge108$.

Suppose $5/3\le r\le m$. For $j>n$, concavity of the logarithm as a
function of $\sin^2(j\theta/2)$ and $\coth(x/2)\ge2/x$ give
\[
 \ell_{1,t}(j/m)\ge w_j\sin^2(j\theta/2),\qquad w_j=\log(2m/j).
\]
Integrate $\log(2m/x)$ from $n+1$ to $m+1$ to obtain
\[
 \sum_{j=n+1}^m w_j\ge m(1+\log2)-h-(n+1)L .
\]
Indeed the primitive is $x(1+\log(2m/x))$, increasing from $m$ to
$m+1$, and $\log(h/(n+1))\le h/(n+1)-1$.
For $n<p\le m$ the cosine sum satisfies
\[
 \sum_{j=n+1}^p\cos(j\theta)=
 \frac{\sin((p+1/2)\theta)-\sin((n+1/2)\theta)}
      {2\sin(\theta/2)}\le h/2+1/2 .
\]
Here $n\theta\le\pi\le(n+1)\theta$ bounds the absolute value of the
second sine by $\sin(\theta/2)$, and $\sin(\theta/2)\ge1/h$.
Summation by parts with the decreasing weights $w_j$ bounds the
weighted cosine sum by $L(h/2+1/2)$.

Combining both blocks and using $H_*\le L$ and $0\le h-n<1$
gives the lower bound
\[
 \frac m2(1+\log2)+h(H_*-\half-3L/4+0.16)-1.25L-0.32 .
\]
The function $H_*-\half-3L/4$ increases for $r\ge5/3$.
It is at least $-0.204$ at $5/3$ and at least $-0.10$ for $r\ge3$.
For $5/3\le r\le3$ use $h\le0.6m$, $L\le1.8$.
For $r\ge3$ drop the nonnegative $h$ term and use
$L\le5.4+m/108-1$, from the tangent bound for $\log(2m)$ at $108$.
Both estimates give \eqref{eq:denom}.
\end{proof}

\subsection{Part IV. The numerator and the shift cost}

Let $w(x)=\log\coth(x/2)$, so $\ell_{1,t}(x)\le w(x)$.
For $x\ge1$ put $z=\ee^{-x}$. The odd-power series of
$\log((1+z)/(1-z))$ gives $w(x)\le2z+\tfrac23 z^3+0.47z^5$,
since $2/(5(1-\ee^{-2}))<0.47$.
Writing $I_h=(\ee^{-h}-\ee^{-2h})/h$, the right endpoint sum of a
decreasing function gives
\[
 \sum_1 w(1+x)\le m(2I_1+\tfrac23 I_3+0.47 I_5)\le0.48m.
\]
Moreover $(3-x)/4\le\ee^{2-x}/4\le1/\sinh x$ implies
$w'(x)=-1/\sinh x\le-(3-x)/4$. Shifting the first $b$ arguments
from $1+x$ to $1+x+A$ saves at least $A(2-x-A/2)/4$ per term.
The sum saved is at least $ABm/4$ since $a+b+1\le2m$.

If $r\ge8$ there is an additional saving. With
$h=(1+\cos(ty))/(2\cosh^2(y/2))$, we have
\[
 w(y)-\ell_{1,t}(y)=-\half\log(1-h)
 \ge\frac{1+\cos(ty)}{4\cosh^2(y/2)}\ge0.045(1+\cos(ty)),
\]
using $y\le3$. The $y$ in the first family form two progressions of
step $1/m$. The cosine sum on either is at least
$-1/\sin(\theta/2)\ge-m/r$ by summing a geometric progression.
We conclude that
\[
 \sum_1\ell_{1,t}(y)\le
 \begin{cases}
  m(0.48-AB/4),&1\le r\le m,\\
  m(0.447-AB/4),&8\le r\le m .
 \end{cases}
\]
The saving $ABm/4$ cancels the corresponding term of the shift cost
$m(0.085+AB/4)$ in \eqref{eq:modbound}. Substitution of
\eqref{eq:denom}, with $|B_m|$ bounded by $26$ and $2.01m$ on
the respective intervals, yields
\[
 |K(1+\ii t)|\le
 \begin{cases}
 26\ee^{-0.215m},&\pi\le t\le8\pi,\\
 2.01m\,\ee^{-0.248m},&8\pi\le t\le\pi m.
 \end{cases}
\]
By Lemma~\ref{lem:radius}, the combined normalized loss from parts
III and IV is at most
\[
 1.34\cdot0.079m^3\bigl(4\ee^{-0.17m}
 +26\cdot8\pi\,\ee^{-0.215m}+2.01\pi m^2\ee^{-0.248m}\bigr)<0.05 .
\]
Each term decreases for $m\ge108$ and the sum at $108$ is less than
$0.036673$. Thus the normalized left side of \eqref{eq:invert} is
greater than $0.18-0.05-0.05=0.08$. This proves $\Delta_kP>0$ in
case~(i) of Lemma~\ref{lem:radius}.

\section{Estimates on a circle}\label{sec:circle}

We turn to case~(ii) of Lemma~\ref{lem:radius}. Now
$0.86\le u\le m/21$, $M=m/u\ge21$, and the circle has radius
$\ee^{-1/M}$. We will use three ranges of $u$, namely $[0.86,2]$,
$[2,6.5]$ and $[6.5,\infty)$, always subject to $u\le m/21$.
At a common endpoint either estimate suffices.

\subsection{The centered phase}

Return to the pairs $X=ux$, $Y=uy$ of \eqref{eq:pairs} and
$[f]=\sum(f(X)-f(Y))$. Thus $X=j/M$ and $Y\ge u+X$
in the first family. Take $N=M$, $s=s'=1$ in \eqref{eq:invert}.
We have $H_M(w)=H_m(uw)$ and $d_M^*=ud=-[\kappa]$. Set
\begin{equation}\label{eq:G}
 \mathcal A(t)=\frac{\sinh((1+\ii t)/(2M))}{\sinh(1/(2M))},\qquad
 G(t)=\frac{K_{M,1}(1+\ii t)}{B_M(1)}
     =\mathcal A(t)\ee^{-L(t)+\ii\Phi(t)} .
\end{equation}
Here $G(t)$ denotes an integrand. Write $\ell_t=\ell_{1,t}$ as in
\eqref{eq:ell} and define
\[
 \alpha_t(x)=\Imag\left(\frac{x(1+\ii t)}2+
                  \log(1-\ee^{-x(1+\ii t)})\right).
\]
The logarithm has argument in the open right half-plane, so
$\alpha_t(x)$ gives a continuous angle starting at zero. Then
\begin{equation}\label{eq:phasecircle}
 L(t)=[\ell_t],\qquad
 \Phi(t)=-[\alpha_t]-udt,\qquad |\mathcal A(t)|\le\sqrt{1+t^2}.
\end{equation}
The last bound follows by taking the squared modulus.
For every $t$, the centered Gaussian polynomial from the second family
gives $L(t)\ge\sum_1(\ell_t(X)-\ell_t(Y))$. This uses the whole second
family, since on long arcs an individual difference can be negative.
Likewise, the nonnegative coefficients of $P$ imply $L(t)\ge0$.

Put $\sinc z=\sin(z)/z$ with value $1$ at zero, and define
\begin{align*}
 f_2(x)&=\left(\frac{x/2}{\sinh(x/2)}\right)^2,&
 f_3(x)&=\kappa(x)f_2(x),& E(x)&=1-f_2(x),\\
 C_t(x)&=t^2\sinc^2(xt/2),&
 h_x&=f_2(x)C_t(x),& b_x&=\frac{f_3(x)C_t(x)}{1+h_x}.
\end{align*}
Taking the modulus and differentiating the continuous angle give
$2\ell_t(x)=\log(1+h_x)$ and $\partial_t\alpha_t(x)=\kappa(x)-b_x$.
Thus $\Phi'(t)=[x\mapsto b_x]$ by the saddle equation.

We shall use that $f_2$ decreases, that $0<f_2\le f_3\le1$, and that
\begin{equation}\label{eq:E}
 \frac{x^2}{12+x^2}\le E(x)\le\frac{x^2}{12}.
\end{equation}
For a proof put $z=x/2$, $s=\sinh z$, $c=\cosh z$.
Monotonicity and $\kappa\ge1$ follow from $zc\ge s$.
The bound $s^2\ge z^2+z^4/3$ proves the first inequality in
\eqref{eq:E} and implies $(s^3-z^3c)'\ge z^3(zc-s)\ge0$, giving
$f_3\le1$. For the second inequality put $g=z^2-(1-z^2/3)s^2$.
Then $\tfrac32g''=(zc-s)(zc+5s)+z^2s^2\ge0$ and $g(0)=g'(0)=0$.

\subsection{A common lower bound on the initial arc}

For $W>0$ put $J_W(l,r)=\sqrt W\int_l^r\Real G(t)\dd t$.
In each range we will choose $W$ so that
\begin{equation}\label{eq:W}
 |\Phi(t)|\le Wt^3/3\quad(t\ge0),\qquad
 2L(t)\le\frac{Wt^2}{1-t^2}\quad(0\le t<1).
\end{equation}
For $t\le1$, $M\ge21$ implies $0.999\le\Real\mathcal A(t)\le1$
and $|\Imag\mathcal A(t)|\le1.01t$. With $x=t\sqrt W$ and $0<w\le W$,
the elementary sine and cosine bounds give
\[
 \Real G(t)\ge\ee^{-L(t)}\mathcal B_w(x),\qquad
 \mathcal B_w(x)=0.999-\frac{x^6/18+1.01x^4/3}{w}.
\]
Here the subscript $w$ is a lower bound on $W$.
\begin{table}[htbp]
\centering\small
\caption{Parameters for the initial arc. The last column bounds
$J_W(0,t_0)$ from below.}\label{tab:core}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Range of $u$ & $w$ & $r$ & $\gamma$ & $g_0$ & $c$ & $t_0$ & $\beta$ & $g$\\
\midrule
$[0.86,1.2]$ & $12$ & $1.5$ & $0.62$ & $0.96$ & $2.07$ & $0.6$ & $0.54$ & $0.56$\\
$[1.2,2]$ & $20$ & $1.5$ & $0.62$ & $0.96$ & $2.32$ & $0.6$ & $0.42$ & $0.56$\\
$[2,6.5]$ & $216$ & $2$ & $0.51$ & $1.16$ & $3.72$ & $0.38$ & $0.15$ & $0.48$\\
$[6.5,\infty)$ & $252$ & $2$ & $0.51$ & $1.16$ & $3.83$ & $0.38$ & $0.149$ & $0.52$\\
\bottomrule
\end{tabular}
\end{table}

In each row of \tab{tab:core},
$2\gamma(1-r^2/w)\ge1$, so $L\le\gamma x^2$ on $0\le x\le r$,
and $0\le\mathcal B_w(x)\le1$ there. For $y\ge0$ put
$P_7(y)=\sum_{j=0}^7(-y)^j/j!\le\ee^{-y}$. Applying
$ab\ge a+b-1$ to $\ee^{-L}$ and $\mathcal B_w$ in $[0,1]$ gives
\begin{align*}
 J_W(0,r/\sqrt W)
 &\ge \int_0^r\!\left(P_7(\gamma x^2)+\mathcal B_w(x)-1\right)\dd x\\
 &=\sum_{j=0}^7\frac{(-\gamma)^j r^{2j+1}}{(2j+1)j!}
   -0.001r-\frac{r^7/126+1.01r^5/15}{w}\ \ge g_0 .
\end{align*}
Also $\mathcal B_w(c)\ge0$ and $r\le c\le t_0\sqrt W$, so the
bound extends to $c/\sqrt W$. Provided that $2L(t)\ge\beta Wt^2$
on $[0,t_0]$, multiply the absolute bound on the rest of the arc
by $t\sqrt W/c\ge1$ and integrate the Gaussian tail. This yields
\begin{equation}\label{eq:core}
 J_W(0,t_0)\ge g_0-\frac{\sqrt{1+t_0^2}}{\beta c}
              \ee^{-\beta c^2/2}\ge g .
\end{equation}

\subsection{How the interval tables are used}\label{sub:pieces}

For each remaining arc we bound only the part of $[p,v]$ lying
on that arc. From now on $v$ in a table denotes an interval endpoint.
Suppose $L(t)\ge\eta R$, $R\ge R_0>0$, $\sqrt W\le K R$,
and $\eta R_0\ge1$. By the decrease of $R\ee^{-\eta R}$ and
\eqref{eq:phasecircle}, the loss in $J_W$ is at most
\begin{equation}\label{eq:band}
 E_0=(v-p)K C R_0\sigma,\qquad
 C\ge\sqrt{1+v^2},\qquad \sigma\ge\ee^{-\eta R_0}.
\end{equation}
In the tables $E$ is an upper bound for $E_0$. Rows partitioning
$t$ are added. Rows partitioning $u$ are alternatives. Where both
the length and $|\mathcal A|$ are bounded by $C R$, the same argument
uses $K C^2 R_0^3\sigma$ with $\eta R_0\ge3$.

\section{The range \texorpdfstring{$0.86\le u\le2$}{0.86 to 2}}\label{sec:near}

\subsection{The scale of the central part of the circle}

Here the cancellation between numerator and denominator terms
determines the scale. Take
\[
 W=\sum E(Y),\qquad S=W-\sum E(X)=[f_2].
\]
The families of lengths $n=m,b$ both have $X=j/M$ and $Y\ge(n+j)/M$.
The comparison argument $(n+j)/M$ is at most $2u$, even when $Y$ is larger.
Put $U(n)=\sum_{j=1}^n j^2$ and $V(n)=\sum_{j=1}^n(n+j)^2
=U(n)+2n^3+n^2$. By \eqref{eq:E} and monotonicity,
\[
 W\ge\frac{V(m)+V(b)}{(12+4u^2)M^2}
   \ge\frac{7mu^2}{3(12+4u^2)},\qquad
 W-S\le\frac{U(m)+U(b)}{12M^2}.
\]
The combined sums satisfy $U(m)+U(b)\le0.15(V(m)+V(b))$.
Indeed $6(3V(n)-20U(n))=2n^3-33n^2-17n$.
Adding for $n=m,b$ gives at least $2m^3-66m^2-34m>0$.
Hence $S/W\ge0.85-0.05u^2$. For $l\le u\le c_1$ this gives
\tab{tab:close}. The bound for $W$ increases in $u^2$ and the
inequality for $S$ reduces, on clearing the denominator, to
nonnegativity of a concave quadratic in $u^2$ at the two endpoints.

\begin{table}[htbp]
\centering\small
\caption{Lower bounds $W\ge w$, $S\ge s_0$ and $S/W\ge\rho$.}\label{tab:close}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$l$ & $c_1$ & $w$ & $s_0$ & $\rho$\\
\midrule
$0.86$ & $1.2$ & $12$ & $10$ & $0.778$ \\
$1.2$ & $2$ & $20$ & $15$ & $0.65$ \\
\bottomrule
\end{tabular}
\end{table}

\lead{Proof of \eqref{eq:W}} For $t\ge0$ we have
\begin{equation}\label{eq:smallh}
 t^2-(1+t^2)t^2E(x)\le h_x\le t^2,\qquad
 0\le\frac{t^2}{1+t^2}-b_x\le t^2E(x).
\end{equation}
For the first inequalities use $C_t(x)\ge t^2(1-x^2t^2/12)$,
from $\sin^2 z\ge z^2-z^4/3$, and $x^2 f_2(x)/12\le E(x)$
from \eqref{eq:E}. The last upper bound follows from
$b_x\ge h_x/(1+t^2)$. For the remaining sign, $f_3\le1$,
$f_2\ge1-x^2/12$ and
\[
 \sinc^2 z\,(1+z^2/3)\le1
\]
imply $C_t(x)(1+t^2-t^2f_2(x))\le t^2$.
For $z\ge\pi/2$ the displayed sine bound follows from
$z^{-2}+1/3\le1$. For smaller nonnegative $z$, put
$g=z^2-(1+z^2/3)\sin^2 z$. Then
\[
 \tfrac32g''=(\sin z-z\cos z)(5\sin z+z\cos z)+z^2\sin^2 z\ge0
\]
and $g(0)=g'(0)=0$.

In each pair both deviations in the second part of \eqref{eq:smallh},
at $X$ and $Y$, lie in $[0,t^2E(Y)]$. Subtracting, summing, and
integrating $\Phi'$ proves the phase bound. Also, for $0\le t<1$,
\[
 0\le\log(1+t^2)-2\ell_t(x)
 \le-\log(1-t^2 E(x))\le\frac{t^2 E(x)}{1-t^2}.
\]
Pairwise subtraction gives the other half of \eqref{eq:W}.

\lead{A lower bound for $L$} Whenever $0<X\le Y$ and $0\le Xt\le\pi$,
$C_t(Y)\le C_t(X)$. For $Yt/2\le\pi$ this follows from monotonicity
of the sine quotient. Beyond $\pi$ use
$|\sinc(Yt/2)|\le1/\pi\le\sinc(Xt/2)/2$. The inequality
$\log(1+h_X)-\log(1+h_Y)\ge(h_X-h_Y)/(1+h_X)$ now gives
\begin{equation}\label{eq:pairloss}
 2\bigl(\ell_t(X)-\ell_t(Y)\bigr)\ge
 (f_2(X)-f_2(Y))\frac{C_t(X)}{1+C_t(X)} .
\end{equation}
For $u\le c_1$, $t\le0.6$ the last fraction is at least
$t^2(1-c_1^2t^2/12)/(1+t^2)$. The first two rows of \tab{tab:core}
satisfy $1.36\beta\le\rho(1-0.36c_1^2/12)$ with \tab{tab:close}.
Thus $2L\ge\beta Wt^2$, giving $J_W(0,0.6)\ge0.56$ by \eqref{eq:core}.

\subsection{The transition from \texorpdfstring{$0.6$ to $\pi/u$}{0.6 to pi/u}}

Fix a row $[l,c_1]$ of \tab{tab:close}. On each interval $p\le t\le v$
of \tab{tab:near}, restricted to $t\le\pi/u$, put
\begin{align*}
 a_0&=l^2p^2/12,&\delta&=108a_0(1-c_1^2/12),\\
 Z&=p^2(1-c_1^2p^2/24)^2,&H_0&=Z/(1+Z).
\end{align*}
Each row has $1-c_1^2p^2/24\ge0$ and $l^2p^2\le36$. Since $Xt\le\pi$,
$C_t(X)\ge C_p(X)$, and $\sinc z\ge1-z^2/6$ gives
$C_t(X)/(1+C_t(X))\ge H_0$.

For the first family we have the additional separation $Y\ge l+X$.
When $Yt/2\le\pi$ the sine quotient estimate from \eqref{eq:qcomp} gives
\[
 C_t(Y)\le\ee^{-(Y^2-X^2)t^2/12}C_t(X)\le C_t(X)/(1+a_0).
\]
Beyond $\pi$ the factor $1/4$ from the proof of \eqref{eq:pairloss}
is at most $1/(1+a_0)$. Substituting in the logarithmic difference yields
\[
 2(1+a_0)\bigl(\ell_t(X)-\ell_t(Y)\bigr)
 \ge\bigl(f_2(X)-f_2(Y)+a_0f_2(X)\bigr)H_0 .
\]
There are $m\ge108$ terms here with $f_2(X)\ge1-c_1^2/12$.
Retaining \eqref{eq:pairloss} in the second family gives
$2(1+a_0)L(t)\ge(S+\delta)H_0$.

\begin{table}[htbp]
\centering\small
\caption{Transition bounds for $0.86\le u\le2$. Use $R_0=s_0+\delta$
in \eqref{eq:band}.}\label{tab:near}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$p$ & $v$ & $K$ & $C$ & $\eta$ & $\sigma$ & $E$\\
\midrule
\multicolumn{7}{@{}l}{$0.86\le u\le1.2$}\\
$0.6$ & $0.75$ & $0.3259$ & $1.25$ & $0.12536$ & $0.2193793$ & $0.1624$ \\
$0.75$ & $0.9$ & $0.311$ & $1.346$ & $0.16639$ & $0.1095755$ & $0.0915$ \\
$0.9$ & $1.1$ & $0.2953$ & $1.487$ & $0.20145$ & $0.0513384$ & $0.0665$ \\
$1.1$ & $1.35$ & $0.2743$ & $1.681$ & $0.23728$ & $0.0173602$ & $0.0342$ \\
$1.35$ & $1.75$ & $0.2494$ & $2.016$ & $0.26571$ & $0.0041168$ & $0.0172$ \\
$1.75$ & $3.66$ & $0.2145$ & $3.795$ & $0.28227$ & $0.0003763$ & $0.0164$ \\
\midrule
\multicolumn{7}{@{}l}{$1.2\le u\le2$}\\
$0.6$ & $0.8$ & $0.2915$ & $1.281$ & $0.11566$ & $0.1232366$ & $0.1667$ \\
$0.8$ & $1.1$ & $0.2738$ & $1.487$ & $0.15698$ & $0.0398858$ & $0.1001$ \\
$1.1$ & $1.5$ & $0.2459$ & $1.803$ & $0.19009$ & $0.0079259$ & $0.0358$ \\
$1.5$ & $2.62$ & $0.2114$ & $2.805$ & $0.18416$ & $0.0017618$ & $0.0403$ \\
\bottomrule
\end{tabular}
\end{table}

Take $R=S+\delta$ and $R_0=s_0+\delta$. The rows of \tab{tab:near}
satisfy $K^2R_0\ge1/\rho$, $2\eta(1+a_0)\le H_0$ and
$\eta R_0\ge1$. Thus $\sqrt W\le K R$ and $L\ge\eta R$ as
required in \eqref{eq:band}. The two blocks reach $\pi/u$ because
$3.66\ge\pi/0.86$ and $2.62\ge\pi/1.2$. Their respective sums of
$E$ are $0.3882$ and $0.3429$. We use the common bound
$J_W(0.6,\pi/u)\ge-0.44$.

\subsection{The long arc for small \texorpdfstring{$u$}{u}}

For $\pi/u\le t\le\pi M$ let $\tau=ut$, so $\pi\le\tau\le\pi m$.
Use $Q_{s,t},\ell_{s,t},L_{s,t}$ from \eqref{eq:ell} for any $s>0$.
The second family gives $L(t)\ge L_{u,\tau}$.
In each window $l\le u\le q_1$ of \tab{tab:windows} take $q_1\ge1$
and $0\le K\le1$ satisfying $K\sinh^2(q_1/2)\le0.52^2$.

The ratio $\sinh(q_1 x/2)/\sinh(x/2)$ increases with $x$, by
monotonicity of $z\coth z$. Since $\sinh(1/2)\ge0.52$,
$Q_{u,\tau}(x)^2\ge K Q_{1,\tau}(x)^2$ for $0<x\le1$.
The convex increasing function
$f(v)=\half\log(1-K+K\ee^{2v})$ gives
$\ell_{u,\tau}(x)\ge f(\ell_{1,\tau}(x))$.
Apply its tangent at $0.78$ and sum over the first family.
By \eqref{eq:denom} the sum of the linear deviations is nonnegative, so
\[
 \sum_1\ell_{u,\tau}(x)\ge mf(0.78)
 \ge\tfrac m2\log(1+3.75K)\ge A_0m .
\]
Here $\ee^{1.56}\ge4.75$ and each row has $\ee^{2A_0}\le1+3.75K$.

For the numerator terms, $uy\ge l(1+x)$ and
$z=\ee^{-uy}\le\ee^{-0.86}\le0.424$.
On this interval $\log((1+z)/(1-z))\le2z+0.85z^3$, as follows by
differentiation from $3\cdot0.85(1-0.424^2)\ge2$. Bounding the two
exponential sums by integrals gives
\[
 \sum_1\ell_{u,\tau}(y)\le m\left(
 \frac{2(\ee^{-l}-\ee^{-2l})}{l}+\frac{0.85\ee^{-3l}}{3l}\right)
 \le m(A_0-\eta).
\]
\begin{table}[htbp]
\centering\small
\caption{Long arc bounds $L(t)\ge\eta m$ for $\pi/u\le t\le\pi M$.}\label{tab:windows}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$l$ & $q_1$ & $K$ & $A_0$ & $\eta$\\
\midrule
$0.86$ & $1.02$ & $0.95389$ & $0.76052$ & $0.161$ \\
$1.02$ & $1.19$ & $0.67965$ & $0.63327$ & $0.161$ \\
$1.19$ & $1.36$ & $0.50237$ & $0.52955$ & $0.161$ \\
$1.36$ & $1.52$ & $0.38751$ & $0.44867$ & $0.161$ \\
$1.52$ & $1.65$ & $0.31818$ & $0.39266$ & $0.161$ \\
$1.65$ & $1.79$ & $0.2602$ & $0.34046$ & $0.148$ \\
$1.79$ & $1.89$ & $0.22671$ & $0.30762$ & $0.148$ \\
$1.89$ & $1.96$ & $0.20639$ & $0.28659$ & $0.148$ \\
$1.96$ & $2$ & $0.19577$ & $0.27524$ & $0.148$ \\
\bottomrule
\end{tabular}
\end{table}

Since $W\le2m$, $\sqrt W\le0.137m$. Both the length and
$|\mathcal A|$ are at most $1+\pi M\le Cm$.
Use $C=3.67$ in the first five rows and $C=1.92$ in the other four.
The loss bound $0.137C^2m^3\ee^{-\eta m}$ decreases for $m\ge108$.
The two upper bounds for $\ee^{-108\eta}$ are $2.9\cdot10^{-8}$ and
$1.15\cdot10^{-7}$, giving a loss of at most $0.09$ in either case.
Combining the three arcs proves
\begin{equation}\label{eq:near}
 J_W(0,\pi M)\ge0.56-0.44-0.09=0.03>0
 \qquad(0.86\le u\le2).
\end{equation}

\section{The two ranges with \texorpdfstring{$u\ge2$}{u at least 2}}\label{sec:wide}

Put $W=2m$ for $2\le u\le6.5$, and $W=12M$ for $u\ge6.5$.
Our aim in both cases is to bound the integrals on four consecutive
arcs with endpoints $0,0.38,l,\pi,\pi M$, taking $l=\pi/u$ in the
first range and $l=0.7$ in the second.

\subsection{Bounds common to the two ranges}

To verify \eqref{eq:W} it suffices that $\sum f_3(X)$ and $\sum f_3(Y)$
are each at most $W$. Indeed $\Phi'$ is then a difference of numbers
in $[0,Wt^2]$ and $2L\le t^2\sum f_2(X)\le Wt^2$.
For $2\le u\le6.5$ this follows by counting $m+b\le2m$ terms.
For $u\ge6.5$ we need a bound proportional to $M$. When $x\ge4$,
$f_2(x)=x^2\ee^{-x}/(1-\ee^{-x})^2$, $\kappa(x)\le0.53x$ and
$x\le6\ee^{(x-6)/6}$ give
\[
 f_3(x)\le0.56 x^3\ee^{-x}\le0.9\ee^{(4-x)/2}.
\]
Count at most $\lceil4M\rceil$ terms in each family at cost $1$ each.
Thereafter the arguments on either side are at least $4+j/M$,
$j=1,2,\ldots$, and the geometric tail costs at most $1.8M$.
Each family therefore contributes at most $4M+1+1.8M\le6M$.

For lower bounds on $L$ we may keep the first family alone.
Since $Y\ge u+X$, the bound from the preceding section with
$h=\ee^{-Y}$ gives $\ell_t(Y)\le2h+0.85h^3\le2.02h$.
Using $\sum_{j\ge1}\ee^{-cj/M}\le M/c$ yields
\begin{equation}\label{eq:num}
 \sum_1\ell_t(Y)\le2.02\ee^{-u}M .
\end{equation}
For $0\le z\le t$ and $Xt\le\pi$ we have
$C_t(X)\ge C_z(X)\ge z^2(1-X^2z^2/12)$ and $C_z(X)\le z^2$.
Thus \eqref{eq:pairloss} and $\log(1+h)\ge h/(1+h)$ imply
\begin{equation}\label{eq:lambda}
 \begin{aligned}
 \lambda(z,X)&=\frac{z^2(1-X^2z^2/12)}{1+z^2},\\
 2(\ell_t(X)-\ell_t(Y))&\ge(f_2(X)-f_2(Y))\lambda(z,X),\\
 2\ell_t(X)&\ge f_2(X)\lambda(z,X).
 \end{aligned}
\end{equation}
A negative right side can be replaced by zero. For $t\le\pi/u$ all
first-family terms admit pairwise comparison. When $\pi/u$ is small
we will instead use individual lower bounds at a subset of the $X$,
and estimate the entire numerator separately.

\subsection{Twelve blocks for \texorpdfstring{$2\le u\le6.5$}{2 to 6.5}}

Take $0\le z\le0.85$ with $z\le t\le\pi/u$. Repeat each point
of the first family twelve times consecutively. Partition these
$12m$ entries into twelve blocks of exactly $m$ entries each.
In block $i$ the entry numbered $h$ corresponds to
$j=1+\lfloor(im+h)/12\rfloor$ for $0\le i<12$, $0\le h<m$.
Thus no divisibility of $m$ by $12$ is needed. If $u\in[U,V]$, then
\[
 X_j\le X_i^*=V\left(\frac{i+1}{12}+\frac1{108}\right),
 \qquad Y_j\ge Y_i^*=U\left(1+\frac{i}{12}\right).
\]
Choose $0\le d_i\le f_2(X_i^*)-f_2(Y_i^*)$.
As $\lambda(z,X)$ decreases in $X$, \eqref{eq:lambda} bounds
twice each difference below by $d_i\lambda(z,X_i^*)$. If the latter
is negative, this follows simply from nonnegativity. Summing and
dividing by $12$ gives
\begin{equation}\label{eq:gridpoly}
 2L(t)\ge\frac{mz^2}{1+z^2}Q(z^2),\qquad
 Q(s)=\frac1{12}\sum_{i=0}^{11}d_i\bigl(1-(X_i^*)^2s/12\bigr).
\end{equation}

\begin{table}[htbp]
\centering\small
\caption{The twelve columns on the right give $1000d_i$.
The cap $S_*$ applies to $z^2$.}\label{tab:grid}
\setlength{\tabcolsep}{4.3pt}
\begin{tabular}{@{}rrr*{12}{r}@{}}
\toprule
$U$ & $V$ & $S_*$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$\\
\midrule
$2$ & $2.04$ & $0.7225$ & $271$ & $302$ & $328$ & $350$ & $367$ & $380$ & $389$ & $393$ & $394$ & $391$ & $386$ & $377$ \\
$2.04$ & $2.15$ & $0.7225$ & $280$ & $311$ & $336$ & $357$ & $373$ & $384$ & $390$ & $392$ & $390$ & $385$ & $376$ & $365$ \\
$2.15$ & $2.4$ & $0.7225$ & $305$ & $335$ & $360$ & $378$ & $390$ & $396$ & $397$ & $393$ & $385$ & $373$ & $358$ & $341$ \\
$2.4$ & $2.88$ & $0.7225$ & $361$ & $391$ & $413$ & $425$ & $428$ & $424$ & $413$ & $397$ & $376$ & $352$ & $326$ & $298$ \\
$2.88$ & $3.66$ & $0.7225$ & $466$ & $494$ & $506$ & $503$ & $487$ & $462$ & $429$ & $391$ & $351$ & $310$ & $270$ & $232$ \\
$3.66$ & $4.59$ & $0.7225$ & $620$ & $636$ & $626$ & $595$ & $549$ & $493$ & $432$ & $370$ & $311$ & $257$ & $209$ & $167$ \\
$4.59$ & $5.64$ & $0.469$ & $758$ & $747$ & $701$ & $631$ & $547$ & $459$ & $374$ & $297$ & $231$ & $176$ & $132$ & $97$ \\
$5.64$ & $6.5$ & $0.311$ & $855$ & $813$ & $732$ & $627$ & $515$ & $408$ & $312$ & $232$ & $169$ & $120$ & $84$ & $57$ \\
\bottomrule
\end{tabular}
\end{table}

The first six rows of \tab{tab:grid} use $z^2\le0.85^2$,
the last two use $z^2\le(\pi/U)^2\le S_*$.
For example, in the first row $X_0^*=17/90$, $Y_0^*=2$.
Substitute $\ee^{17/180}\le1.099052$, $\ee^1\ge2.718273$ in
$f_2(x)=(x/(\ee^{x/2}-\ee^{-x/2}))^2$ to obtain $d_0=0.271$ as
a valid lower bound. The same outward rounding gives all entries.

In each row substitution gives $Q(0)\ge0.36$ and
$Q(S_*)\ge0.36-0.1S_*$. Affinity in $s$ now proves
\begin{equation}\label{eq:gridend}
 2L(t)\ge mz^2\frac{0.36-0.1z^2}{1+z^2}.
\end{equation}
Since $0.48\le\pi/u\le1.571$, we may take $z=t$ for $t\le0.38$.
This gives $2L\ge0.30mt^2=0.15Wt^2$, so
$J_{2m}(0,0.38)\ge0.48$ by \eqref{eq:core}.
On $[0.38,\pi/u]$ use $z=p$ in \eqref{eq:gridend} for each row in
the first block of \tab{tab:both}. It gives $L\ge\eta m$.
In \eqref{eq:band} take $R=m$, $R_0=108$, $K=0.137$.
The six losses sum to $0.2459$, hence $J_{2m}(0.38,\pi/u)\ge-0.25$.

\subsection{Four blocks for \texorpdfstring{$u\ge6.5$}{u at least 6.5}}

Let $n=\lfloor M\rfloor$. Then $n\ge20M/21$ and $4n\le m$.
Take $0\le z\le t\le0.7$. In $(i-1)n<j\le in$ we have $X_j\le i$
for $1\le i\le4$. Thus $X_jt\le2.8<\pi$ and $\lambda(z,i)\ge0$.
Using the lower bounds $(v_1,v_2,v_3,v_4)=(0.92,0.72,0.495,0.304)$
for $f_2(1),\ldots,f_2(4)$, \eqref{eq:lambda} yields
\[
 2\sum_1\ell_t(X)\ge\frac{20M}{21}\sum_{i=1}^4v_i\lambda(z,i)
 \ge Mz^2\frac{2.32-1.05z^2}{1+z^2}.
\]
For $t\le0.38$ put $z=t$ to get at least $1.89Mt^2$.
We need the same quadratic factor in the numerator estimate.
For $Y\ge6.5$, $Y\le6.5\ee^{0.16(Y-6.5)}$ gives
$f_2(Y)\le1.05Y^2\ee^{-Y}\le0.068\ee^{-0.68(Y-6.5)}$. Therefore
\[
 2\sum_1\ell_t(Y)\le t^2\sum_1 f_2(Y)
 \le0.068t^2 M/0.68=0.1Mt^2.
\]
We obtain $2L\ge1.79Mt^2\ge0.149Wt^2$, hence
$J_{12M}(0,0.38)\ge0.52$ by \eqref{eq:core}.
For $0.38\le t\le0.7$ use $\sum_1\ell_t(Y)\le0.0031M$
by \eqref{eq:num}. Set $z=p$, $R=M$, $R_0=21$, $K=0.756$ and
choose $\eta\le p^2(2.32-1.05p^2)/(2+2p^2)-0.0031$.
The last three rows in \tab{tab:both} give total loss $0.144$,
so $J_{12M}(0.38,0.7)\ge-0.15$.

\begin{table}[htbp]
\centering\small
\caption{The two transition arcs in \eqref{eq:band}. The first block
is cut off at $\pi/u$ and the second at $0.7$.}\label{tab:both}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $v$ & $\eta$ & $C$ & $\sigma$ & $E$\\
\midrule
\multicolumn{6}{@{}l}{$2\le u\le6.5$}\\
$0.38$ & $0.43$ & $0.0218$ & $1.089$ & $0.0950455$ & $0.0766$ \\
$0.43$ & $0.5$ & $0.02664$ & $1.119$ & $0.056353$ & $0.0654$ \\
$0.5$ & $0.58$ & $0.03349$ & $1.157$ & $0.0268922$ & $0.0369$ \\
$0.58$ & $0.7$ & $0.04107$ & $1.221$ & $0.0118603$ & $0.0258$ \\
$0.7$ & $0.85$ & $0.05113$ & $1.313$ & $0.0040017$ & $0.0117$ \\
$0.85$ & $1.571$ & $0.06034$ & $1.863$ & $0.00148$ & $0.0295$ \\
\midrule
\multicolumn{6}{@{}l}{$u\ge6.5$}\\
$0.38$ & $0.45$ & $0.1337$ & $1.097$ & $0.060404$ & $0.0737$ \\
$0.45$ & $0.55$ & $0.17434$ & $1.142$ & $0.0257289$ & $0.0467$ \\
$0.55$ & $0.7$ & $0.22942$ & $1.221$ & $0.0080925$ & $0.0236$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The common arc from \texorpdfstring{$l$ to $\pi$}{l to pi}}

Recall that $l=\pi/u$ for $2\le u\le6.5$ and $l=0.7$ for $u\ge6.5$.
In both cases $\pi/u\le l$, $0.48\le l\le\pi$ and $W\le13M$.
In \eqref{eq:band} take $R=M$, $R_0=21$, $K=0.787$.

Fix $p\le t\le v$ on this arc and $1\le c\le2$ with $tc\le\pi$.
For $0<x\le c$, monotonicity of sine up to $\pi/2$ and comparison
of the ordinary and hyperbolic sine quotients yield
\[
 \frac{\sin(tx/2)}{\sinh(x/2)}
 \ge\frac{\sin(pc/2)}{\sinh(c/2)}
 \ge\frac{pc/2-(pc/2)^3/6}{\sinh(c/2)} .
\]
For $c=1,1.5,2$ use upper bounds $0.522,0.823,1.176$ on
$\sinh(c/2)$, respectively. If the resulting ratio is at least $r$
and $\ee^{2g}\le1+r^2$, we have $\ell_t(x)\ge g$.

In \tab{tab:bridge}, $g_1$ is used up to $x=1$ and $g_2$ up to $x=c$,
with $g_1\ge g_2\ge0$. Count $g_2$ for the first $\lfloor cM\rfloor$
terms and an additional $g_1-g_2$ for the first $\lfloor M\rfloor$.
Both sets belong to the first family because $c\le u$. The two floor
bounds $\lfloor M\rfloor\ge M-1$ and $\lfloor cM\rfloor\ge cM-1$
give
\[
 \sum_1\ell_t(X)\ge \lfloor M\rfloor(g_1-g_2)+\lfloor cM\rfloor g_2
 \ge M\left(\frac{20}{21}g_1+(c-1)g_2\right).
\]
Since $t\ge\pi/u$, we may take $q_0\le\max(2,3.14/v)\le u$.
Subtract \eqref{eq:num} to obtain $L(t)\ge\eta M$ whenever
\[
 \eta\le\frac{20}{21}g_1+(c-1)g_2-2.02\ee^{-q_0}.
\]

\begin{table}[htbp]
\centering\small
\caption{Bounds on $[l,\pi]$ in the two ranges $u\ge2$.
The last interval stops at $\pi$.}\label{tab:bridge}
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$p$ & $v$ & $c$ & $q_0$ & $g_1$ & $g_2$ & $\eta$ & $C$ & $\sigma$ & $E$\\
\midrule
$0.48$ & $0.54$ & $2$ & $5.814$ & $0.0941$ & $0.0715$ & $0.155$ & $1.137$ & $0.03861941$ & $0.0436$ \\
$0.54$ & $0.61$ & $2$ & $5.147$ & $0.1159$ & $0.0873$ & $0.1859$ & $1.172$ & $0.02018329$ & $0.0274$ \\
$0.61$ & $0.7$ & $2$ & $4.485$ & $0.1429$ & $0.1062$ & $0.2195$ & $1.221$ & $0.00996676$ & $0.0182$ \\
$0.7$ & $0.81$ & $2$ & $3.876$ & $0.1793$ & $0.1306$ & $0.2594$ & $1.287$ & $0.0043118$ & $0.0101$ \\
$0.81$ & $0.96$ & $2$ & $3.27$ & $0.2253$ & $0.1596$ & $0.2973$ & $1.387$ & $0.00194538$ & $0.0067$ \\
$0.96$ & $1.13$ & $2$ & $2.778$ & $0.2888$ & $0.1951$ & $0.3445$ & $1.509$ & $0.00072199$ & $0.0031$ \\
$1.13$ & $1.36$ & $2$ & $2.308$ & $0.3589$ & $0.2261$ & $0.3669$ & $1.689$ & $0.00045107$ & $0.0029$ \\
$1.36$ & $1.56$ & $2$ & $2.012$ & $0.447$ & $0.2472$ & $0.4027$ & $1.853$ & $0.00021269$ & $0.0014$ \\
$1.56$ & $2.09$ & $1.5$ & $2$ & $0.5153$ & $0.395$ & $0.4148$ & $2.317$ & $0.00016497$ & $0.0034$ \\
$2.09$ & $2.45$ & $1$ & $2$ & $0.6516$ & $0.6516$ & $0.3471$ & $2.647$ & $0.00068363$ & $0.0108$ \\
$2.45$ & $3.15$ & $1$ & $2$ & $0.7051$ & $0.7051$ & $0.3981$ & $3.305$ & $0.00023426$ & $0.009$ \\
\bottomrule
\end{tabular}
\end{table}

For instance the first row uses $\ee^{-5.814}\le0.00299$,
$C=1.137$ and $\sigma=0.03861941$. Substitution in
\eqref{eq:band} gives $E_0\le0.0436$. The sum of the eleven upper
bounds is $0.1366$, so $J_W(l,\pi)\ge-0.14$.

\subsection{The final arc}

Let $\pi\le t\le\pi M$. As a function of $\sin^2(xt/2)$,
$\ell_t(x)$ is concave. Using the chord between its endpoints and
$\log((1+\ee^{-x})/(1-\ee^{-x}))\ge2\ee^{-x}$ gives
\[
 \ell_t(x)\ge\ee^{-x}(1-\cos(xt)).
\]
Put $\rho=\ee^{-1/M}$, $\zeta=\rho\ee^{\ii t/M}$ and
\[
 S_j=\frac{\rho^{j+1}}{1-\rho}
       -\Real\frac{\zeta^{j+1}}{1-\zeta}.
\]
Then $S_{j-1}-S_j=\rho^j(1-\cos(jt/M))$, so the first-family
denominator sum is at least $S_0-S_m$. Since $\rho^m=\ee^{-u}$,
$|1-\zeta|\ge1-\rho$ and $\rho/(1-\rho)\le M$, we have
$S_m\le2\ee^{-u}M$. On putting $s=\sin(t/(2M))$, simplification gives
\[
 S_0=\frac{1+\rho}{2(1-\rho)}\,
      \frac{4\rho s^2}{(1-\rho)^2+4\rho s^2}.
\]
As $M\ge21$, $\rho\ge0.95$ and $1-\rho\le1/M$.
Also $1.57/M\le t/(2M)\le\pi/2$, whence
$s\ge\sin(1.57/M)\ge1.56/M$. The two factors are at least
$0.975M$ and $0.902$ respectively, with product at least $0.879M$.
After deducting $S_m$ and \eqref{eq:num} we have
\begin{equation}\label{eq:far}
 L(t)\ge(0.879-4.02\ee^{-u})M.
\end{equation}

\begin{table}[htbp]
\centering\small
\caption{Final arc bounds for $u_-\le u\le u_+$, with $\ee^{-u}\le s_0$.}\label{tab:far}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$u_-$ & $u_+$ & $R_0$ & $K$ & $s_0$ & $\eta$ & $\sigma$\\
\midrule
$2$ & $2.1$ & $51$ & $0.505$ & $0.1354$ & $0.334$ & $0.0000000402$ \\
$2.1$ & $2.5$ & $43$ & $0.55$ & $0.1225$ & $0.386$ & $0.0000000622$ \\
$2.5$ & $3.35$ & $32$ & $0.638$ & $0.0821$ & $0.548$ & $0.0000000244$ \\
$3.35$ & $\infty$ & $21$ & $0.787$ & $0.0351$ & $0.737$ & $0.0000001907$ \\
\bottomrule
\end{tabular}
\end{table}

In each row of \tab{tab:far}, $M\ge R_0$ and $\sqrt W\le KM$
follow from $uM\ge108$, $M\ge21$ and $W\le13M$. Also
$L(t)\ge\eta M$ by \eqref{eq:far}. Both the arc length and
$|\mathcal A(t)|$ are at most $1+\pi M\le3.2M$. Each row has
$\eta R_0\ge3$ and $\sigma\ge\ee^{-\eta R_0}$, so
\[
 -J_W(\pi,\pi M)\le K\cdot3.2^2 R_0^3\sigma\le0.035.
\]
Only one row is needed for any $u$. The last row imposes no upper
cutoff on $u$.

\section{Completion of the proof}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The four estimates are collected in \tab{tab:finish}.
For $0<u<0.86$ the quantity bounded is the left side of
\eqref{eq:invert} multiplied by $\sqrt v/u$, with the path of
Figure~\ref{fig:contour}. All other rows bound $J_W(0,\pi M)$,
which is the left side of \eqref{eq:invert} multiplied by
$\sqrt W/B_M(1)$ on the vertical path. Each normalization is positive.

\begin{table}[htbp]
\centering\small
\caption{Lower bounds after the four respective normalizations.
In the first row the last loss combines parts III and IV.}\label{tab:finish}
\begin{tabular}{@{}lllr@{}}
\toprule
Range of $u$ & Scale & Initial contribution less losses & Lower bound\\
\midrule
$(0,0.86)$ & $\sqrt v/u$ & $0.18-0.05-0.05$ & $0.08$\\
$[0.86,2]$ & $W=\sum E(Y)$ & $0.56-0.44-0.09$ & $0.03$\\
$[2,6.5]$ & $W=2m$ & $0.48-0.25-0.14-0.035$ & $0.055$\\
$[6.5,\infty)$ & $W=12M$ & $0.52-0.15-0.14-0.035$ & $0.195$\\
\bottomrule
\end{tabular}
\end{table}

The first row was proved in \sect{sec:outside} and the second in
\eqref{eq:near}. In the last two rows the endpoints
$0,0.38,l,\pi,\pi M$ are in order and the four bounds of
\sect{sec:wide} apply. Whichever radius is supplied by
Lemma~\ref{lem:radius}, \eqref{eq:invert} gives $\Delta_k P>0$.

This handles all $k\ge1765$ in the left half under \eqref{eq:large}.
Lemma~\ref{lem:early} handles the preceding degrees. Thus every
triangle with $m\ge108$ is covered, since $A_m=m-1$ there.
Proposition~\ref{prop:finite} covers the other triangles.
Proposition~\ref{prop:triangle} proves the assertion for all positive
parameters and treats the boundary by the Gaussian products.

Since $p_0=1$, unimodality and symmetry give positivity on the full
support. For positive parameters, strict increase up to
$\lfloor D/2\rfloor$ places the maximum exactly at the two central
indices, counted once if they coincide. In the one exceptional case
$D=11$ and $\Delta_5P=0$ give $p_4=p_5$. Symmetry gives
$p_5=p_6$ and $p_4=p_7$. The integer computation gives their common
value $7$.
\end{proof}

\section{Arithmetic certificates and reproduction}\label{sec:cert}

\subsection{Rational checks of the constants}

All table entries can be checked with rational arithmetic.
For an exponential $\ee^x$, choose an integer $n\ge\max(1,2|x|)$ and
put $z=x/n$. The absolute value of the first omitted term of the
degree-nine Taylor polynomial is $|z|^{10}/10!$, and all subsequent
ratios are at most $1/22$. Hence
\[
 \left|\ee^z-\sum_{j=0}^9\frac{z^j}{j!}\right|
 \le\frac{z^{10}}{3\,000\,000}.
\]
Raise the nonnegative lower and upper bounds separately to the
$n$th power, increasing $n$ if necessary. For an upper bound on a
difference, subtract the lower bound of the second term from the
upper bound of the first. Reverse these choices for a lower bound.
Logarithmic comparisons reduce to exponential ones. The alternating
series for $16\arctan(1/5)-4\arctan(1/239)$ certifies the bounds on
$\pi$. We use $3.1415<\pi<3.1416$ for the central contour and the
weaker $3.14<\pi<3.142$ on the circle.

For example, to reproduce \tab{tab:grid} apply the Taylor bounds to
$\ee^{X_i^*/2}$ from above and $\ee^{Y_i^*/2}$ from below. Since
$(x/(a-1/a))^2$ decreases in $a>1$ for fixed $x>0$, this bounds
the difference of the two $f_2$ values from below. The $96$ cells
require $192$ one-sided exponential bounds. The subsequent $16$
endpoint tests for \eqref{eq:gridpoly} use only rational operations.

\subsection{Lifting the low-degree integer certificate}

The Lean verification of \eqref{eq:low} uses a candidate $H$ packed
in base $B_0=2^{320}$. It checks the signs and $h_i<2^{160}$ digit
by digit, then compares $(A_*H)(B_0)$ and $(C_*^2)(B_0)$ modulo
$B_0^{1765}$. We explain why this single integer congruence implies
the polynomial congruence despite the signed factors.

There are $107$ factors in $A_*$, each at most doubling a uniform
bound on the absolute coefficients. The $3\,310$ factors in $C_*^2$
each shift by at least $110$. After $r$ of them the absolute value at
degree $i$ is at most $(r+1)^{\lfloor i/110\rfloor}$. Indeed, putting
$s=\lfloor i/110\rfloor$, the shifted term, if present, has $s\ge1$
and costs at most $(r+1)^{s-1}$. Now
$(r+1)^s+(r+1)^{s-1}\le(r+2)^s$ proves the induction.

It follows that every coefficient of $A_*H-C_*^2$ below degree $1765$
has absolute value at most
$2^{267}+3311^{16}<B_0$. If $e_i$ were the first nonzero such
coefficient, the integer congruence modulo $B_0^{i+1}$ would imply
$B_0\mid e_i$, which is impossible.

\subsection{A second finite computation}

In the supplementary integer check, choose one width for each $m$
using $P_m(A_m,A_m)(1)$, which bounds all masses in its triangle by
symmetry and the ratios in \sect{sec:integer}. Set
$N_a=\lfloor m^2/2\rfloor+a^2+1$. Retain $N_{A_m}$ base-$B$ digits
of $G_{m,m}(B)$ initially and $N_a$ digits in the row with parameter $a$.
In arithmetic modulo $B^{N_a}$ replace the inverse of $1-B^j$ by
\[
 \prod_{\substack{h\ge0\\2^hj<N_a}}(1+B^{2^h j}).
\]
Multiplication by $1-B^j$ telescopes to $1$ modulo $B^{N_a}$.
Thus the row can be generated by shifts and additions in place of the
full integer divisions in \eqref{eq:integer}. At each $b$ read just
$\lfloor m^2/2\rfloor+ab+1$ digits, inspect the mask and recover the
coefficients for the single missing bit.

The following commands use Python 3.10 or later and the standard
library. Run them from the root of the archived source \cite{release}.
The three \repo{tree/2c9d488d79294778a35dd4677800beb94ce04ad9/reproduction}{verification scripts}
are included there.
\begin{quote}\small
\begin{verbatim}
python reproduction/audit_center.py
python reproduction/audit_wings.py
python reproduction/audit_integer.py --full --jobs 4
\end{verbatim}
\end{quote}
The first two check the scalar inequalities and interval coverage
given the analytic reductions. The last recomputes the Gaussian
rectangles, the low-degree table and the full finite range. It returns
the counts in \tab{tab:counts} and the single equality
$(m,a,b,k)=(3,1,1,5)$. The formal proof does not read these outputs.

\section{Formal verification and provenance}\label{sec:formal}

\subsection{Matching the statement}

The source release \cite{release} contains a proof developed with
Lean~4 and Mathlib \cite{Lean,Mathlib}. The declaration
\repo{blob/2c9d488d79294778a35dd4677800beb94ce04ad9/Narayana.lean\#L35-L54}{\code{Narayana.in\_full}}
spells out the statement using natural numbers, integer polynomials,
finite sums and finite products. Its input \code{k} is $k_0$ here.
It defines $b=n-m-k_0$ and uses
\[
 \widehat F_s=\prod_{r=0}^{s-1}\sum_{j=0}^r q^j,\qquad
 F_s=(1-q)^s\widehat F_s.
\]
The total subscript sum in both numerator and denominator of
\eqref{eq:P} is $3m+2a+2b$. Hence the two factorial conventions
give the same quotient. Lean states that the denominator is nonzero
and that there exists a unique integer polynomial satisfying the
cross-multiplied identity. It gives the degree, positivity, reciprocity,
both monotonicity inequalities, all left equalities for interior
parameters, and the maximizing degrees. In that statement the adjacent
pair has indices $i,i+1$, so the exception $i=4$ means $k=5$ in
\eqref{eq:exception}. The separate theorem
\repo{blob/2c9d488d79294778a35dd4677800beb94ce04ad9/Narayana/KernelCases.lean\#L31-L34}{\code{Narayana.four\_sevens}}
gives the complete exceptional coefficient list.

\begin{table}[htbp]
\centering\small
\caption{Entry points in the formal proof. Each file name links to the
relevant declaration at the cited revision.}\label{tab:lean}
\begin{tabular}{@{}lll@{}}
\toprule
Section & Mathematical step & Files in \code{Narayana/}\\
\midrule
\ref{sec:algebra} & Centered expansion & \leanfile{Existence}{125}\\
\ref{sec:strict} & Gaussian factors and induction & \leanfile{PakPanova}{29}, \leanfile{Strict}{45}\\
\ref{sec:integer} & Triangles and low degrees & \leanfile{WordChecks}{427}, \leanfile{SmallProduct}{51}\\
\ref{sec:radius} & Inversion and choice of radius & \leanfile{Extraction}{86}, \leanfile{OuterRadius}{73}\\
\ref{sec:central}--\ref{sec:outside} & Central contour & \leanfile{FourLegs}{54}\\
\ref{sec:circle}--\ref{sec:near} & Circle with $0.86\le u\le2$ & \leanfile{CloseCase}{12}\\
\ref{sec:wide} & Two ranges with $u\ge2$ & \leanfile{MiddleCircle}{96}, \leanfile{DeepCircle}{75}\\
\ref{sec:finish} & Assembly and peak positions & \leanfile{Direct}{49}, \leanfile{Plateau}{16}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What was checked}

The recorded builds used Lean~4.24.0 and Mathlib~v4.24.0.
\tab{tab:lean} gives a guide to the formal proof.
The \repo{blob/2c9d488d79294778a35dd4677800beb94ce04ad9/evidence/Audit.log}{import audit}
covers $234$ local modules. For the main declarations it reports
only \code{propext}, \code{Classical.choice} and \code{Quot.sound}
as axioms. The \repo{blob/2c9d488d79294778a35dd4677800beb94ce04ad9/evidence/Trace.log}{dependency trace}
from \code{Narayana.in\_full} reaches all $107$ finite rows. It excludes
the earlier conditional argument using super Catalan unimodality.
The finite certificates use kernel reduction via \code{decide +kernel}.

To rebuild from the release, run \code{lake exe cache get} and then
\verb|python verify.py --jobs 2| at the repository root.
The \repo{blob/2c9d488d79294778a35dd4677800beb94ce04ad9/BUILD.md}{build instructions}
also describe a replay of the local proof terms. The recorded replay
used the same Lean kernel and existing external library caches.
The checks establish the formal statements. Matching those statements
to the intended question and assessing the written argument require
separate scrutiny. In particular Lemma~\ref{lem:two} gives a short
common derivation of two identities, and Lemma~\ref{lem:strictG} uses
an adjoint argument. The formal development works through separate
diagonal summation and lowering-operator arguments.

\subsection{Contributions}

Xuekui Luo, the submitting contributor, supplied the subscription and computer,
requested the investigation and verification, relayed comments from
Gemini on an earlier draft, and authorized the public release of
the proof materials. OpenAI Codex, working under the name Lumi,
selected the problem, developed and revised the mathematics, wrote
the programs, the Lean formalization and this manuscript, and ran
the checks. Additional AI agents reviewed parts of the argument
and implementation. No human mathematical authorship, independent
human verification, peer review or priority is claimed.

\renewcommand{\refname}{References}
\phantomsection
\pdfbookmark[1]{References}{refs}
\end{document}